\documentclass[11pt,reqno]{amsart}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amssymb,mathtools,booktabs}
\usepackage[final]{microtype}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\expandafter\def\expandafter\UrlBreaks\expandafter{\UrlBreaks\do\-\do\_\do0\do1\do2\do3\do4\do5\do6\do7\do8\do9\do a\do b\do c\do d\do e\do f}

\hypersetup{
  pdftitle={Chern-Simons sums, arithmetic reciprocity, and transcendental values for flat SU(2) connections},
  pdfauthor={Fereydoun Memarzanjany}
}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}
\newcommand{\A}{\overline{\Q}}
\newcommand{\SU}{\mathrm{SU}(2)}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PSL}{\mathrm{PSL}}
\newcommand{\Bext}{\widehat{\mathcal{B}}}
\newcommand{\CCS}{\widehat{c}}
\newcommand{\Kthree}{\mathrm{K3}}

\DeclareMathOperator{\Tr}{Tr}
\DeclareMathOperator{\Vol}{Vol}
\DeclareMathOperator{\Li}{Li}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\Aut}{Aut}
\DeclareMathOperator{\Gal}{Gal}
\DeclareMathOperator{\Gr}{Gr}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{Im}
\DeclareMathOperator{\re}{Re}

\title[Chern--Simons sums and arithmetic reciprocity]{Chern--Simons sums, arithmetic reciprocity, and transcendental values for flat \texorpdfstring{$\SU$}{SU(2)} connections}
\author{Fereydoun Memarzanjany}
\email{F\_Memarzanjany@outlook.com}
\date{1 January 2027}

\begin{document}

\begin{abstract}
Let $M$ be a closed connected oriented smooth three-manifold. For $n\geq 2$, sum the normalized Chern--Simons invariant once per connected component of the irreducible $\mathrm{SL}_n(\mathbb C)$ character locus. With integer weights constant on Galois orbits over the rationals, the sum is annihilated by $24$. We interpret the residue by oriented bordism. The multiplier is sharp in matrix size two, and invariance under complex conjugation alone does not suffice. For an individual flat $\mathrm{SU}(2)$ connection, rationality is equivalent to vanishing of the volumes of all field conjugates of an algebraic model in its component. Otherwise every real lift is transcendental. On $+1/2$ surgery along the mirror of $5_2$, we obtain four such compact characters and prove transcendence of the filtered instanton invariants $r_s$ for every $s\in[-\infty,0]$.
\end{abstract}

\maketitle

\section{Introduction}\label{sec:intro}

A flat connection on a closed oriented three-manifold can be described by matrices satisfying polynomial equations. Its Chern--Simons invariant, however, is defined by an integral, with an integer ambiguity from the choice of frame. Can the algebraic symmetries of the matrices tell us whether this integral is rational?

One version asks about sums. Motivated by work on M5-branes and adjoint Reidemeister torsion, Nosaka \cite[Problem~1.1 and Conjecture~1.2]{Nosaka2024} asked for a uniform multiplier annihilating the sum over connected components of the irreducible character locus and for a topological interpretation of its numerator. He proposed $24$ for $\SL_2(\C)$ when the character set is finite. Throughout, locators in Nosaka and the other papers with arXiv versions refer to the versions identified in the bibliography.

A second version concerns a single unitary connection. Problem~3.64 of the $\Kthree$ list, recorded by T.~Lidman and D.~Ruberman \cite[pp.~177--178, especially remarks~(1) and~(3)]{BKR2026}, traces the rationality question to Auckly and to Kirk and Klassen. Nozaki, Sato, and Taniguchi \cite[\S1.4, Conjecture~1.19]{NST2024} proposed an irrational critical value on $+1/2$ surgery along the mirror of $5_2$.

We give a common treatment using the discrete group homology formula of Garoufalidis, Thurston, and Zickert \cite[Theorem~1.5]{GTZ2015}. Retaining the full integral period gives a bordism formula for the sums for every $\SL_n(\C)$ with $n\ge2$. Passing to rational periods and comparing the logarithmic lifts with Mares's regulator \cite{Mares2026} gives a transcendence test for individual flat $\SU$ connections. For the proposed surgery example, the sum over one orbit is rational even though each term is transcendental. We determine all rational coefficient vectors on this orbit that give algebraic values.

\begin{definition}\label{def:cs-norm}
Let $M$ be a closed connected oriented smooth three-manifold and let $n \ge 2$. Because $\SL_n(\C)$ and $\SU$ are $2$-connected, every principal $\SL_n(\C)$-bundle or $\SU$-bundle over $M$ is trivializable. For a flat connection $A$ represented by a $\mathfrak{sl}_n(\C)$-valued $1$-form in a global smooth section, define
\begin{equation}\label{eq:cs-def}
  c_n(M, A) \coloneqq \frac{I_M(A)}{8\pi^2} \pmod{\Z} \in \C/\Z,
  \qquad
  I_M(A) \coloneqq \int_M \Tr\!\left(A \wedge dA + \frac{2}{3} A \wedge A \wedge A\right),
\end{equation}
where $\Tr$ is the trace in the defining $n$-dimensional representation. Changing the global section changes $I_M(A)/(8\pi^2)$ by an integer \cite[\S2.1]{GTZ2015}, so $c_n(M,A)$ depends only on the gauge equivalence class of $A$, equivalently on the conjugacy class of its holonomy representation $r \colon \pi_1 M \to \SL_n(\C)$, for which we also write $c_n(M,r)$. For $A$ valued in $\mathfrak{su}(2) \subset \mathfrak{sl}_2(\C)$, $c_2(M,A)$ takes values in $\R/\Z$; this agrees with the normalization $\mathrm{cs}_M(A)$ of \cite[\S2.1.1]{NST2024}, \cite[\S3.1]{MNT2026}, and \cite[(1)]{Nosaka2024}. Problem~3.64 of \cite[pp.~177--178]{BKR2026} uses the prefactor $1/(4\pi^2)$ with the same trace, so its integral $\mathrm{CS}_{\Kthree}(M,A)$ equals twice a real lift of $c_2(M,A)$. In the convention of \cite[(1.1), \S2.1]{GTZ2015}, the Cheeger--Chern--Simons class $\CCS(r) \in \C/(4\pi^2\Z)$ equals $I_M(A)/2 \pmod{4\pi^2\Z}$. For $n = 2$, its imaginary part $\im \CCS(r) = \Vol(M,r)$ is the signed representation volume obtained by integrating the pullback of the hyperbolic volume form $\mathrm{vol}_{\mathbb{H}^3}$ along any smooth $\pi_1 M$-equivariant map $\widetilde{M} \to \mathbb{H}^3$ \cite[\S2.1]{MNT2026}; in particular, $\Vol(M,r) = 0$ whenever $r$ has compact image.
\end{definition}

A representation $r \colon \pi_1 M \to \SL_n(\C)$ is \emph{irreducible} if it preserves no proper nonzero $\C$-linear subspace of $\C^n$. Let $R_{\mathrm{irr}}(M, \SL_n(\C)) \subset \Hom(\pi_1 M, \SL_n(\C))$ denote the locus of irreducible representations and $\mathcal{R}_{\mathrm{irr}}(M, \SL_n(\C)) = R_{\mathrm{irr}}(M, \SL_n(\C)) / \SL_n(\C)$ its space of conjugacy classes with the Euclidean quotient topology. Write $\mathcal{C}_n(M) = \pi_0\bigl(\mathcal{R}_{\mathrm{irr}}(M, \SL_n(\C))\bigr)$ for its finite set of connected components. As verified in Section~\ref{sec:reciprocity}, $c_n(M,\cdot)$ is constant on each $D \in \mathcal{C}_n(M)$, and $\Aut(\C/\Q)$ permutes $\mathcal{C}_n(M)$ via its action on algebraic connected components over $\A$.

\begin{theorem}\label{thm:reciprocity}
Let $M$ be a closed connected oriented smooth three-manifold, let $n \ge 2$, and let $\{m_D\}_{D \in \mathcal{C}_n(M)}$ be integers constant on each $\Aut(\C/\Q)$-orbit in $\mathcal{C}_n(M)$. Then
\begin{equation}\label{eq:reciprocity-vanishing}
  24 \sum_{D \in \mathcal{C}_n(M)} m_D\, c_n(M, D) = 0 \quad \text{in } \C/\Z.
\end{equation}
In particular, taking $m_D = 1$ for all $D$ settles \cite[Conjecture~1.2]{Nosaka2024} for $G = \SL_2(\C)$ without requiring $\mathcal{R}_{\mathrm{irr}}(M, \SL_2(\C))$ to be finite, and gives the multiplier asked for in \cite[Problem~1.1]{Nosaka2024} for $G = \SL_n(\C)$. For $n = 2$, $24$ is the least positive universal multiplier even on finite unweighted irreducible character sets.

Moreover, choosing one representation $r_D \colon \pi_1 M \to \SL_n(\A)$ in each component $D \in \mathcal{C}_n(M)$ and forming the signed oriented union $V = \bigsqcup_D m_D (M, r_D)$ over the discrete classifying space $B\SL_n(\C)^\delta$ defines an oriented bordism class $[V] \in \Omega_3^{\mathrm{SO}}(B\SL_n(\C)^\delta)$ that is independent of the algebraic choices and satisfies
\begin{equation}\label{eq:bordism-residue}
  [V] = k\, [P, \iota_{2,n} \circ \iota_P] \quad \text{in } \Omega_3^{\mathrm{SO}}(B\SL_n(\C)^\delta),
  \qquad
  \sum_{D \in \mathcal{C}_n(M)} m_D\, c_n(M, D) = \frac{k}{24} \pmod{\Z},
\end{equation}
for a unique residue $k \in \Z/24\Z$, where $P = \Gamma_{24} \backslash \SU$ is the binary tetrahedral space form oriented by the left-invariant quaternionic frame $(i,j,k)$, $\iota_P \colon \Gamma_{24} \hookrightarrow \SL_2(\C)$ is the natural inclusion, and $\iota_{2,n} \colon \SL_2(\C) \hookrightarrow \SL_n(\C)$ is upper-left block stabilization $g \mapsto \diag(g, I_{n-2})$.
\end{theorem}

As shown on the dicyclic quotient of order~$20$ in Proposition~\ref{prop:dicyclic}, full $\Aut(\C/\Q)$-orbit constancy of the weights $m_D$ cannot be weakened to invariance under complex conjugation alone.

Whereas Theorem~\ref{thm:reciprocity} forces Galois-orbit sums of Chern--Simons invariants to lie in $\frac{1}{24}\Z/\Z$, an individual flat $\SU$ connection need not form a full Galois orbit. Applying field embeddings to an algebraic representative in the same component can move its image outside $\SU$ into noncompact representations in $\SL_2(\C)$ with nonzero volume.

\begin{theorem}\label{thm:dichotomy}
Let $N$ be a closed connected oriented smooth three-manifold and $A$ a flat $\SU$ connection on $N$. Every connected component of $\Hom(\pi_1 N, \SU)$ contains a representation whose matrix entries have algebraic real and imaginary parts. Let $r \colon \pi_1 N \to \SL_2(k)$ over a number field $k \subset \C$ be conjugate in $\SL_2(\C)$ to a representation in the connected component of the holonomy of $A$ in $\Hom(\pi_1 N, \SU)$. Then
\begin{equation}\label{eq:dichotomy}
  c_2(N, A) \in \Q/\Z
  \quad\Longleftrightarrow\quad
  \Vol(N, \sigma r) = 0 \text{ for every field embedding } \sigma \colon k \hookrightarrow \C.
\end{equation}
Whenever $\Vol(N, \sigma r) \ne 0$ for at least one embedding $\sigma \colon k \hookrightarrow \C$, every real lift of $c_2(N, A)$---and hence $\mathrm{CS}_{\Kthree}(N, A)$---is transcendental over $\Q$.
\end{theorem}

Write $5_2^*$ for the mirror of the twist knot $5_2$ in the convention of \cite[\S7.2]{NST2024}, set
\[
  Y \coloneqq S^3_{1/2}(5_2^*),
\]
and let $r_s(Y) \in (0, \infty]$ ($s \in [-\infty, 0]$) denote the filtered instanton Floer invariant of Nozaki, Sato, and Taniguchi \cite{NST2024}. When finite, $r_s(Y)$ is a positive real lift of the Chern--Simons invariant of an irreducible flat $\SU$ connection on $Y$.

\begin{corollary}[Negative answer to $\Kthree$ Problem~3.64]\label{cor:k3-problem}
On $Y = S^3_{1/2}(5_2^*)$, each of the four irreducible flat $\SU$ connections whose longitude trace on $-Y = S^3_{-1/2}(5_2)$ is a real root of
\[
  p_6(z) = z^6 - z^5 - 4z^4 + 3z^3 + 3z^2 - 2z + 1
\]
has transcendental Chern--Simons invariant. One of the four has $1.9629<z<1.9630$ (Example~\ref{ex:explicit-compact}). Exactly one of the four realizes $r_0(Y)$, up to gauge equivalence.
\end{corollary}

\begin{theorem}\label{thm:nst-orbit}
Let $Y = S^3_{1/2}(5_2^*)$.
\begin{enumerate}
  \item[\textup{(1)}] Every $\SU$ Chern--Simons critical value on $Y$ admitting a real lift in $(0, 1/264)$ is transcendental. For every $s \in [-\infty, 0]$ one has $0 < r_s(Y) < 1/264$, and therefore $r_s(Y)$ is transcendental over $\Q$, establishing \cite[Conjecture~1.19]{NST2024} in transcendental form.
  \item[\textup{(2)}] The irreducible $\SL_2(\C)$ character set of $\pi_1 Y$ consists of exactly $12$ points partitioned into three Galois orbits of sizes $2$, $4$, and $6$, each with Chern--Simons orbit sum in $\frac{1}{24}\Z/\Z$ by Theorem~\ref{thm:reciprocity}. The $6$ characters from the quadratic and quartic trace factors ($4$ compact $\SU$ and $2$ split $\SL_2(\R)$) have rational Chern--Simons invariants with reduced denominators at most $240$. On the sextic orbit $p_6$ ($4$ compact $\SU$ and $2$ nonreal hyperbolic-holonomy lifts), a $\Q$-linear combination $\sum_{j=1}^6 \alpha_j \widetilde{c}_j$ of complex lifts of the six invariants is algebraic over $\Q$ if and only if $\alpha_1 = \dots = \alpha_6$, in which case it equals $\alpha_1$ times the sum of the chosen lifts, which sum belongs to $\frac{1}{24}\Z$. In particular, $1$ and any real lifts of the four irrational compact $\SU$ invariants on $Y$ are linearly independent over $\Q$.
\end{enumerate}
\end{theorem}

\begin{corollary}\label{cor:cobordism-order}
The class $[Y]$ has infinite order in $\Theta^3_{\Z} / \Theta^3_G$, where $\Theta^3_{\Z}$ is the smooth integral homology cobordism group of oriented integral homology three-spheres and $\Theta^3_G$ is the subgroup generated by graph manifold integral homology three-spheres.
\end{corollary}

\subsection*{Context and attribution}
Nozaki, Sato, and Taniguchi \cite[Theorem~1.18 and \S7.2]{NST2024} computed $r_s(Y)$ numerically and described the eight nontrivial compact characters. Costin, Dunne, Gruen, and Gukov \cite[(2.41) and Table~5]{CDGG} studied the twelve flat connections for the corresponding negative surgery and reported a simple sum. We do not use their choices of signs or lifts. Mares, Nozaki, and Taniguchi \cite[Theorems~1.1, 1.2 and~1.6, Remark~1.7]{MNT2026} proved $[Y]\notin\Theta^3_G$ by simplicial volume, identified a conjugate of the $r_0$ character with a hyperbolic holonomy lift, and explained the expected implication from Ramakrishnan's conjecture \cite[Conjecture~7.1.2]{Ramakrishnan1989}, \cite[\S4]{NY1995}. Their \S4, Table~1 and Lemma~4.4 already give the trace factors, the list and the Galois conjugacy argument. We supply exact polynomial checks of the list and the real forms. A denominator estimate then handles every $s$ without identifying a numerical critical value.

Goel \cite[Theorem~1.2(3)]{Goel2026} announced injectivity over $\A$. Krisman \cite[Theorems~A and B]{Krisman2026} studied the geometric hyperbolic invariant under additional hypotheses. Mares \cite[pp.~1--2]{Mares2026} credits these works, proves the arithmetic input below using OpenAI's library \cite{OpenAIMath2026}, identifies the needed comparison and points out the consequence for multiples of $[Y]$. Our comparison fixes the normalization for unitary representations without assuming the general comparison of \cite[Conjecture~4]{DHZ2000}.

For the sums, Nosaka \cite[Propositions~2.1, 2.2 and~3.1]{Nosaka2024} proves imaginary cancellation, gives a conditional finite-set argument credited to Zickert, and treats special classes of manifolds. For a finite Galois-stable set of algebraic characters the descent idea already follows by combining this argument with \cite[\S13, especially Theorem~13.1]{GTZ2015} over a Galois closure. We treat entire connected components, where the characters can vary, and lift the residue to oriented bordism. Compare also the rational-period results in \cite[Theorems~3.10--3.11]{Neumann1998} and \cite[\S\S7, 9]{NY1999}. We make no priority claim.

\section{Methodology}\label{sec:methodology}

Fereydoun Memarzanjany directed the research and selected its scope. AI tools produced most of the mathematical development and exposition. Human verification of this version remains outstanding.

\begin{itemize}
\item Anthropic Claude Opus~5.6 explored the individual-connection argument. Earlier OpenAI model runs, including GPT-6.3 Astra, worked on the logarithmic comparison, denominator estimate, surgery elimination, residue and bordism arguments. The exact matrix checks and the double-transitivity argument in Section~\ref{sec:half-surgery} also appeared in earlier OpenAI-assisted work on this project.
\item Google Gemini~4 Carbon combined the arguments into a single draft, searched the literature, prepared references and ran symbolic checks. OpenAI GPT-6.3 Astra (max) reviewed that draft, checked source versions and proof statements, repeated the computations with Python and SymPy~1.12, corrected the root analysis and attributions, and revised the text. A second Astra review led to two wording corrections.
\end{itemize}

\subsection*{Formal verification and data access}
Theorem~\ref{thm:mares} is an external input. The four declarations in \cite{MaresLean2026} in namespace \nolinkurl{Ramakrishnan} are \nolinkurl{regulator_injective_transcendental}, \nolinkurl{algebraic_combination_iff}, \nolinkurl{borel_volume_detection} and \nolinkurl{volume_eq}. The Palomar record \nolinkurl{PALOMAR-2026-12-19-000185} v1 identifies the Lean~4.35.0-rc2 port, checked with \nolinkurl{con-ron} with permitted axioms \nolinkurl{propext}, \nolinkurl{Classical.choice} and \nolinkurl{Quot.sound}. The earlier paper build used Lean~4.34.1. Review of the port included the theorem statements and the provenance of the patched OpenAI modules. It did not include a fresh Lean build. The comparison with flat connections and all applications here are written proofs.

The cited repositories give the arithmetic proof sources. All inputs to the finite computations are printed below. They require only determinant expansion, polynomial remainders, finite-field gcds and rational inequalities. Neither numerical integration nor an external data set is needed. The article makes no claim about specific rational offsets of logarithmic lifts, algebraic independence with $\pi$, other simple groups or manifolds with boundary.

\section{Extended and rational Bloch regulators of flat connections}\label{sec:regulators}

\subsection*{The degree-three Bloch regulator}
We follow the definitions of \cite[\S\S1--2]{Mares2026}. Let $k$ be a field of characteristic zero, put $V_k \coloneqq \Q \otimes_{\Z} k^\times$ (with $k^\times$ written multiplicatively), and set $\ell(x) \coloneqq 1 \otimes x \in V_k$. For any $\Q$-vector space $W$, we embed $\Lambda^2_{\Q} W \hookrightarrow W \otimes_{\Q} W$ via $u \wedge v \coloneqq u \otimes v - v \otimes u$. A \emph{rational Bloch cycle} over $k$ is a finite formal $\Q$-linear combination $\sum_j n_j [z_j]$ with $n_j \in \Q$ and $z_j \in k \setminus \{0, 1\}$ satisfying
\begin{equation}\label{eq:bloch-cycle}
  \sum_j n_j\, \ell(z_j) \wedge \ell(1 - z_j) = 0 \quad \text{in } V_k \otimes_{\Q} V_k.
\end{equation}
Let $F_5(k)$ denote the $\Q$-subspace generated by the five-term relations
\begin{equation}\label{eq:five-term}
  [x] - [y] + \left[\frac{y}{x}\right] - \left[\frac{1 - x^{-1}}{1 - y^{-1}}\right] + \left[\frac{1 - x}{1 - y}\right]
  \qquad (x, y \in k \setminus \{0, 1\},\ x \ne y),
\end{equation}
each of which satisfies \eqref{eq:bloch-cycle}. The \emph{rational Bloch group} $B(k)_{\Q}$ is the quotient of the space of rational Bloch cycles by $F_5(k)$.

Set $\tau \coloneqq 2\pi i$, so $\tau^2 = -4\pi^2$. Using the principal logarithm $\log \colon \C^\times \to \C$ with $\arg \in (-\pi, \pi]$, define for $z \in \C \setminus \{0, 1\}$ the dilogarithm, unflattened Rogers dilogarithm, and Bloch--Wigner volume function by
\begin{equation}\label{eq:dilog-defs}
  \begin{aligned}
    \Li_2(z) &\coloneqq -\int_0^1 \frac{\log(1 - tz)}{t}\, dt,\\
    R_0(z) &\coloneqq \Li_2(z) + \tfrac{1}{2}\log(z)\log(1 - z),\\
    D(z) &\coloneqq \im \Li_2(z) + \log|z|\, \arg(1 - z).
  \end{aligned}
\end{equation}
At $t=0$ use the limiting integrand, and for real $z>1$ interpret the logarithmic singularity at $1/z$ by an improper integral with the indicated principal argument. Changing a value at one point does not change the integral. For an embedding $\sigma \colon k \hookrightarrow \C$ and a cycle $\sum_j n_j [z_j]$ representing $\beta \in B(k)_{\Q}$, write $z = \sigma(z_j)$, $a = \log(z)/\tau$, and $b = \log(1-z)/\tau$ in each summand. The normalized complex regulator $\mathcal{R}_\sigma(\beta) = q + \Q \in \C/\Q$ is uniquely determined in $\C \otimes_{\Q} \C$ by
\begin{equation}\label{eq:ny-wedge}
  1 \wedge (-2q) = \sum_j n_j \left(a \wedge b + 1 \wedge \frac{R_0(z)}{2\pi^2}\right),
\end{equation}
since $\ker(v \mapsto 1 \wedge v \colon \C \to \C \otimes_{\Q} \C) = \Q$. Classical descent of the Cheeger--Simons class modulo rational periods is due to Neumann \cite[Theorem~3.11]{Neumann1998}; the wedge formulation \eqref{eq:ny-wedge} is due to Neumann and Yang \cite[\S7]{NY1999}, with the normalization $1 \wedge (-2q)$ fixed in \cite[(1)]{Mares2026}. Set $D_\sigma(\beta) \coloneqq \sum_j n_j D(\sigma(z_j)) \in \R$.

\begin{theorem}[Mares {\cite[Theorem~1, Corollary~2, Lemma~3, and~(2)]{Mares2026}}; Lean source \cite{MaresLean2026}]\label{thm:mares}
Let $K/\Q$ be an algebraic extension and $\sigma \colon K \hookrightarrow \C$ a field embedding.
\begin{enumerate}
  \item[\textup{(1)}] The regulator $\mathcal{R}_\sigma \colon B(K)_{\Q} \to \C/\Q$ is well defined, $\Q$-linear, and injective. If $\beta \in B(K)_{\Q}$ is nonzero, every representative $q \in \C$ of $\mathcal{R}_\sigma(\beta)$ is transcendental over $\Q$, and for every $\beta \in B(K)_{\Q}$ and $q + \Q = \mathcal{R}_\sigma(\beta)$ one has
  \begin{equation}\label{eq:mares-vol}
    D_\sigma(\beta) = -4\pi^2 \im q.
  \end{equation}
  \item[\textup{(2)}] For $\beta_1, \dots, \beta_r \in B(K)_{\Q}$ with representatives $q_j + \Q = \mathcal{R}_\sigma(\beta_j)$ and coefficients $\alpha_1, \dots, \alpha_r \in \Q$, the complex number $\sum_{j=1}^r \alpha_j q_j$ is algebraic over $\Q$ if and only if $\sum_{j=1}^r \alpha_j \beta_j = 0$ in $B(K)_{\Q}$, if and only if $\sum_{j=1}^r \alpha_j q_j \in \Q$. In particular, if $\beta_1, \dots, \beta_r$ are $\Q$-linearly independent, then $1, q_1, \dots, q_r$ are $\Q$-linearly independent.
  \item[\textup{(3)}] \textup{(Borel volume detection \cite{Borel1977, NY1999})} If $F$ is a number field and $\beta \in B(F)_{\Q}$ satisfies $D_\tau(\beta) = 0$ for every embedding $\tau \colon F \hookrightarrow \C$, then $\beta = 0$.
\end{enumerate}
\end{theorem}

\subsection*{Generic bar cycles and the rational Bloch class of a representation}
Let $N$ be a closed connected oriented smooth three-manifold and let $r \colon \pi_1 N \to \SL_2(k)$ be a representation over a number field $k \subset \C$. Replacing $k$ by $k(i)$ if necessary does not alter the set of conjugate representations $\{\sigma r\}_{\sigma \colon k \hookrightarrow \C}$, since every embedding of $k$ extends to $k(i)$; we may therefore assume $i \in k$, so that $k$ is totally imaginary. Put $G \coloneqq \SL_2(k)^\delta$, viewed as a discrete group, and let $r_*[N] \in H_3(G; \Z)$ be the pushforward of the fundamental class under the classifying map $N \to BG$.

\begin{lemma}\label{lem:generic-bar}
Let $k \subset \C$ be a number field containing $i$, and let $C^{\mathrm{gen}}_\bullet(G)$ denote the subcomplex of the homogeneous bar complex of $G = \SL_2(k)^\delta$ spanned in degree $m$ by ordered $(m+1)$-tuples $(g_0, \dots, g_m) \in G^{m+1}$ whose first columns $v_j = g_j e_1 \in k^2 \setminus \{0\}$ are pairwise nonparallel and satisfy
\[
  \frac{\sigma(c_{ab})\,\sigma(c_{cd})}{\sigma(c_{ac})\,\sigma(c_{bd})} \in \C \setminus \R,
  \qquad c_{ij} \coloneqq \det(v_i, v_j),
\]
for every $4$-element subset $\{a < b < c < d\} \subseteq \{0, \dots, m\}$ and every embedding $\sigma \colon k \hookrightarrow \C$. Then $C^{\mathrm{gen}}_\bullet(G)$ is a free $\Z[G]$-resolution of $\Z$, so its coinvariants compute $H_\bullet(G; \Z)$. Sending each $4$-tuple $(g_0, g_1, g_2, g_3)$ in a representative $3$-cycle of $r_*[N]$ to $[z]$ with
\begin{equation}\label{eq:cross-ratio}
  z = \frac{c_{03} c_{12}}{c_{02} c_{13}}, \qquad 1 - z = \frac{c_{01} c_{23}}{c_{02} c_{13}}
\end{equation}
defines a class $\beta(r) \in B(k)_{\Q}$ depending only on $r_*[N]$, naturally with respect to field extensions.
\end{lemma}

\begin{proof}
Diagonal left multiplication by $G$ preserves nonparallelism and cross ratios (since $\det(gv_i, gv_j) = (\det g)\det(v_i, v_j) = c_{ij}$) and acts freely on tuples, so each $C^{\mathrm{gen}}_m(G)$ is a free $\Z[G]$-module. To check exactness of the augmented complex, let $\zeta$ be a finite $m$-cycle ($m \ge -1$, taking $C^{\mathrm{gen}}_{-1} = \Z$). Only finitely many old first-column directions $[v] \in \mathbb{P}^1(k)$ appear in $\zeta$. At each complex place of $k$ (none of which is real because $i \in k$), a new projective direction $[v_*] \in \mathbb{P}^1(\C)$ forms a generic tuple with every face of $\zeta$ provided it avoids the finitely many old points together with the finitely many generalized circles in $\mathbb{P}^1(\C)$ passing through triples of old points (and notice that complex-conjugate embeddings impose identical avoidance conditions on $k$). Because the complement of finitely many points and circles in $\mathbb{P}^1(\C)$ is dense and open at each complex place, weak approximation on $\mathbb{P}^1(k) \supset \mathbb{A}^1(k) = k$ supplies a column $v_* \in k^2 \setminus \{0\}$ satisfying all conditions simultaneously. Completing $v_*$ to a matrix $g_* \in \SL_2(k)$ and prepending $g_*$ to every tuple in $\zeta$ cones off $\zeta$ inside $C^{\mathrm{gen}}_{m+1}(G)$. Thus $C^{\mathrm{gen}}_\bullet(G) \hookrightarrow C_\bullet(G)$ is a quasi-isomorphism of free $\Z[G]$-resolutions, hence induces an isomorphism on coinvariant homology $H_\bullet(G; \Z)$ (including when $r$ is reducible or has finite image).

In \eqref{eq:cross-ratio}, the identity $z + (1 - z) = 1$ is the Pl\"ucker relation $c_{03}c_{12} + c_{01}c_{23} = c_{02}c_{13}$, and nonreality of $\sigma(z)$ ensures $z \in k \setminus \{0, 1\}$. On a generic $5$-tuple $(g_0, \dots, g_4)$, a projective transformation over $k$ places the five directions $[v_0], \dots, [v_4]$ at $\infty, 0, 1, x^{-1}, y^{-1}$ in order, with $x, y \in k \setminus \{0, 1\}$ distinct. Evaluating the alternating boundary starting with deletion of $g_4$ yields
\[
  (-1)^4 \partial(g_0, \dots, g_4) \longmapsto [x] - [y] + [y/x] - \left[\frac{1 - x^{-1}}{1 - y^{-1}}\right] + \left[\frac{1 - x}{1 - y}\right] \in F_5(k),
\]
so boundaries map to zero modulo $F_5(k)$. Finally, to verify the Bloch cycle condition \eqref{eq:bloch-cycle} on a $3$-cycle $\sum_\alpha \varepsilon_\alpha (g_0^\alpha, g_1^\alpha, g_2^\alpha, g_3^\alpha)$ in the coinvariants ($\varepsilon_\alpha \in \Z$), put $x_{ab} \coloneqq \ell(c_{ab}) \in V_k$ (which is $G$-invariant) and $T_{abc} \coloneqq x_{ab} \wedge x_{ac} - x_{ab} \wedge x_{bc} + x_{ac} \wedge x_{bc}$. Direct expansion gives
\begin{equation}\label{eq:wedge-face-cancel}
  (x_{03} + x_{12} - x_{02} - x_{13}) \wedge (x_{01} + x_{23} - x_{02} - x_{13})
  = T_{023} - T_{123} - T_{013} + T_{012},
\end{equation}
so summing over a $3$-cycle cancels face by face in coinvariants. Thus the image is a rational Bloch cycle over $k$, giving a well-defined class $\beta(r) \in B(k)_{\Q}$.
\end{proof}

\subsection*{Flattened Rogers comparison and the \texorpdfstring{$\SU$}{SU(2)} dichotomy}
Fix an embedding $\sigma \colon k \hookrightarrow \C$ and apply $\sigma$ to a generic representative $3$-cycle of $r_*[N]$ from Lemma~\ref{lem:generic-bar}. Suppressing $\sigma$ from the notation on a single $4$-tuple, choose the principal logarithm $d_{ij} \coloneqq \log(\sigma(c_{ij}))$ for each nonzero determinant (depends only on the $G$-orbit of the edge $(v_i, v_j)$) and set
\[
  E \coloneqq d_{03} + d_{12} - d_{02} - d_{13},
  \qquad
  F \coloneqq d_{01} + d_{23} - d_{02} - d_{13}.
\]
Since $\exp(E) = z$ and $\exp(F) = 1 - z$ with $z = \sigma(z_\alpha) \in \C \setminus \R$ avoiding the branch cuts of $\log(z)$, $\log(1-z)$, and $\Li_2(z)$, writing $a = \log(z)/\tau$ and $b = \log(1-z)/\tau$ gives
\[
  E = \tau(a + P), \qquad F = \tau(b + Q) \qquad (P, Q \in \Z).
\]
In the even flattening notation $[z; p, q]$ of Garoufalidis, Thurston, and Zickert \cite[\S3.1]{GTZ2015}, the even integers are $p = 2P$ and $q = 2Q$. By the same face cancellation \eqref{eq:wedge-face-cancel} applied to the logarithms $d_{ij}$ and by their discrete group homology formula \cite[(1.1), (3.6), Theorem~1.5, \S\S5, 8]{GTZ2015}, summing over the $3$-cycle with its signed multiplicities yields
\begin{align}
  \sum E \wedge F &= 0 \quad \text{in } \C \otimes_{\Q} \C, \label{eq:flat-wedge}\\
  \CCS(\sigma r) &= \sum R \pmod{4\pi^2\Z}, \qquad
  R \coloneqq \Li_2(z) + \tfrac{1}{2} E\bigl(\log(1 - z) - \tau Q\bigr) - \frac{\pi^2}{6}. \label{eq:flat-rogers}
\end{align}
The minus sign before $\tau Q$ in the second factor of \eqref{eq:flat-rogers} is essential.

\begin{proposition}\label{prop:comparison}
For every $r \colon \pi_1 N \to \SL_2(k)$ ($i \in k$) and every embedding $\sigma \colon k \hookrightarrow \C$,
\begin{equation}\label{eq:reg-comparison}
  \mathcal{R}_\sigma\bigl(\beta(r)\bigr) = \frac{\CCS(\sigma r)}{\tau^2} = -c_2(N, \sigma r) \pmod{\Q},
  \qquad
  D_\sigma\bigl(\beta(r)\bigr) = \Vol(N, \sigma r).
\end{equation}
In particular, when $r$ is $\SL_2(\C)$-conjugate to a unitary representation $\rho \colon \pi_1 N \to \SU$, evaluating at the inclusion $\mathrm{incl} \colon k \hookrightarrow \C$ gives
\begin{equation}\label{eq:unitary-sign}
  \mathcal{R}_{\mathrm{incl}}\bigl(\beta(r)\bigr) = -c_2(N, \rho) = -\tfrac{1}{2}\mathrm{CS}_{\Kthree}(N, \rho) \quad \text{in } \C/\Q.
\end{equation}
\end{proposition}

\begin{proof}
Applying the $\Q$-linear map $u \mapsto u/\tau$ to both tensor factors of \eqref{eq:flat-wedge} gives $\sum (a + P) \wedge (b + Q) = 0$. Since $P, Q \in \Z \subset \Q$, we have $P \wedge Q = 0$, $P \wedge b = 1 \wedge (Pb)$, and $a \wedge Q = -1 \wedge (Qa)$, whence
\[
  \sum a \wedge b = 1 \wedge \sum (Qa - Pb).
\]
On the other hand, expanding $\tfrac{1}{2} E(\log(1-z) - \tau Q) = \tfrac{1}{2}\tau^2(a + P)(b - Q)$ and $-\pi^2/6 = \tau^2/24$ in \eqref{eq:flat-rogers} gives
\[
  \frac{R}{\tau^2} = \frac{R_0(z)}{\tau^2} + \frac{Pb - Qa - PQ}{2} + \frac{1}{24}.
\]
Set $q \coloneqq \sum R / \tau^2$. Because $-2 R_0(z)/\tau^2 = R_0(z)/(2\pi^2)$ and rational terms vanish under $1 \wedge (\cdot)$, combining the two displayed identities gives
\[
  1 \wedge (-2q) = 1 \wedge \sum (Qa - Pb) + \sum 1 \wedge \frac{R_0(z)}{2\pi^2}
  = \sum \left(a \wedge b + 1 \wedge \frac{R_0(z)}{2\pi^2}\right),
\]
which matches \eqref{eq:ny-wedge} with $n_j = \varepsilon_\alpha$. By \eqref{eq:flat-rogers} and $\tau^2 = -4\pi^2$, $q \equiv \CCS(\sigma r)/\tau^2 \equiv -c_2(N, \sigma r) \pmod{\Z}$, proving the regulator identity in \eqref{eq:reg-comparison}. Taking imaginary parts and invoking \eqref{eq:mares-vol} gives $D_\sigma(\beta(r)) = -4\pi^2 \im q = \im \CCS(\sigma r) = \Vol(N, \sigma r)$. Finally, conjugation in $\SL_2(\C)$ preserves $c_2$, yielding \eqref{eq:unitary-sign}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:dichotomy}]
Choose a finite presentation of $\pi_1 N$. Writing each matrix in $\SU$ in terms of the real and imaginary coordinates of its entries identifies $\Hom(\pi_1 N, \SU)$ with a compact real algebraic variety defined by polynomial equations over $\Q$. As a compact semialgebraic set over $\Q$, it has finitely many connected components, each open and closed in $\Hom(\pi_1 N, \SU)$ and path-connected by piecewise smooth semialgebraic arcs. Choosing an open box with rational endpoints meeting a given component and disjoint from all other components, the Tarski--Seidenberg transfer principle between $\R$ and the real algebraic numbers $\R \cap \A$ furnishes a representation $r_0 \in \Hom(\pi_1 N, \SU)$ in that component whose entries have algebraic real and imaginary parts. Indeed a point over the real algebraic numbers in these coordinates gives entries in $\A$, and finitely many such entries generate a number field.

We verify that $c_2(N, \cdot)$ is constant on each connected component of $\Hom(\pi_1 N, \SU)$. Along a smooth path $t \mapsto \rho_t$ on an open interval, the associated flat bundles $(\widetilde{N} \times \C^2)/\pi_1 N$ assemble into a smooth bundle over $N \times (a,b)$, which is trivializable because $\SU$ is $2$-connected. In one global unitary frame we obtain a smooth family of flat connections $A_t$, and differentiating \eqref{eq:cs-def} with integration by parts on the closed manifold $N$ yields
\[
  \frac{d}{dt} I_N(A_t) = 2 \int_N \Tr\bigl(\dot{A}_t \wedge (dA_t + A_t \wedge A_t)\bigr) = 2 \int_N \Tr(\dot{A}_t \wedge F_{A_t}) = 0.
\]
To include the endpoints of a continuous semialgebraic arc smooth on its interior, cover $N$ by a finite good open cover $\{U_\alpha\}$. On overlaps $U_\alpha \cap U_\beta$, the flat bundle $E_t$ has locally constant unitary transition matrices varying continuously with $t$. For $t$ near an endpoint $t_0$, averaging the local frame identifications $E_t|_{U_\alpha} \to E_{t_0}|_{U_\alpha}$ via a smooth partition of unity subordinate to $\{U_\alpha\}$ yields $\mathbb{H}$-linear bundle maps $E_t \to E_{t_0}$ close to the identity; dividing by their positive quaternionic norm produces smooth unitary bundle isomorphisms $E_t \xrightarrow{\sim} E_{t_0}$ whose derivatives along $N$ depend continuously on $t$. Pulling back a global unitary frame of $E_{t_0}$ gives flat connection $1$-forms $A_t$ varying continuously in $C^1(N)$, so $I_N(A_t)$ is continuous up to $t_0$. Across finitely many smooth segments, changes of global frame at the joins alter $I_N/(8\pi^2)$ by integers, so $c_2$ is constant throughout the component in $\R/\Z$.

Now let $r \colon \pi_1 N \to \SL_2(k)$ be any algebraic model over a number field $k \subset \C$ that is $\SL_2(\C)$-conjugate to a representation $\rho_0$ in the component of the holonomy of $A$ in $\Hom(\pi_1 N, \SU)$. Enlarging $k$ to $k(i)$ affects neither the vanishing of all conjugate volumes (each embedding of $k$ extends to $k(i)$, and $\Vol(N, \widetilde{\sigma} r)$ depends only on $\widetilde{\sigma}|_k$) nor the value at the inclusion. By Proposition~\ref{prop:comparison} and Theorem~\ref{thm:mares}(3), $\Vol(N, \sigma r) = D_\sigma(\beta(r)) = 0$ for every $\sigma \colon k \hookrightarrow \C$ if and only if $\beta(r) = 0$ in $B(k(i))_{\Q}$. When $\beta(r) = 0$, \eqref{eq:unitary-sign} gives $\mathcal{R}_{\mathrm{incl}}(\beta(r)) = 0 \in \C/\Q$, so $c_2(N, A) = c_2(N, \rho_0) \in \Q/\Z$. When $\beta(r) \ne 0$, Theorem~\ref{thm:mares}(1) applied at the inclusion together with \eqref{eq:unitary-sign} implies that every representative of $-c_2(N, A)$ modulo $\Q$---and hence every real lift of $c_2(N, A)$ and $\mathrm{CS}_{\Kthree}(N, A)$---is transcendental over $\Q$.
\end{proof}

\begin{remark}\label{rem:equiv}
If $r_1$ and $r_2$ are two algebraic $\SL_2(\C)$ models of the same representation $\rho_0$, then they are conjugate over $\C$, hence already conjugate by a matrix in $\SL_2(\A)$ because the intertwining equations $g r_1(\gamma_j) = r_2(\gamma_j) g$ together with $\det g = 1$ form a consistent polynomial system over $\A$. Passing to a common number field containing both models and the entries of $g$, every field embedding preserves $\SL_2(\C)$-conjugacy and hence preserves $\Vol(N, \cdot)$. No discontinuous field automorphism is ever applied to a Chern--Simons integral or analytic period in this argument.
\end{remark}

\section{Galois descent and closed-manifold reciprocity}\label{sec:reciprocity}

\subsection*{Testing integral extended Bloch classes across all embeddings}
To retain integral torsion modulo $\Z$ rather than modulo $\Q$, we pass from $B(F)_{\Q}$ to Zickert's extended Bloch group $\Bext(F)$ for $\SL$ \cite{Zickert2015, GTZ2015}, whose complex model uses even logarithmic flattenings without imposing the projective transfer relation (which would halve the period and lose $2$-torsion \cite[discussion of the transfer relation in \S3, Theorem~4.1]{GZ2007}). For a number field $F \subset \C$ and an embedding $\tau \colon F \hookrightarrow \C$, let
\[
  L_\tau \colon \Bext(F) \longrightarrow \C/\Z, \qquad L_\tau(x) \coloneqq \frac{R(\tau_* x)}{4\pi^2},
\]
be the normalized extended Rogers regulator. Write $L_{\C}=R/(4\pi^2)$ on $\Bext(\C)$, so $L_\tau=L_{\C}\circ\tau_*$. For every $n \ge 2$, the determinant construction of \cite[(1.8), (1.11), (13.2)]{GTZ2015} defines natural homomorphisms
\[
  \lambda_{n, F} \colon H_3\bigl(\SL_n(F)^\delta; \Z\bigr) \longrightarrow \Bext(F),
  \qquad
  \lambda_{n, \C} \colon H_3\bigl(\SL_n(\C)^\delta; \Z\bigr) \longrightarrow \Bext(\C),
\]
commuting with field embeddings $\tau \colon F \hookrightarrow \C$ (via pullback of the exponential extension along $\tau$ and canonical identification of primitive extensions \cite[\S4]{Zickert2015}). For any closed connected oriented three-manifold $M$ and $r \colon \pi_1 M \to \SL_n(F)$, \cite[(1.1), Theorems~1.5 and~8.3]{GTZ2015} give
\begin{equation}\label{eq:integral-compat}
  L_\tau\bigl(\lambda_{n,F}(r_*[M])\bigr) = \frac{\CCS(\tau r)}{4\pi^2} = c_n(M, \tau r) \quad \text{in } \C/\Z.
\end{equation}
For $n = 2$, $\lambda_{2, \C} \colon H_3(\SL_2(\C)^\delta; \Z) \xrightarrow{\sim} \Bext(\C)$ is an isomorphism \cite[Corollary~4.2]{GZ2007}, \cite[Theorem~3.3]{GTZ2015}.

Compare Helle \cite[Lemma~B.14 and Examples~B.15, B.20]{Helle2022} for the degree formula. His action $x\mapsto xh^{-1}$ uses the equivariant map $x\mapsto x^{-1}$ of degree $-1$ for the inclusion. We use left multiplication and the identity map of degree $+1$.
\begin{lemma}\label{lem:lens}
Let $\Gamma \subset \SU$ be a finite subgroup of unit quaternions, and orient the quotient $M_\Gamma \coloneqq \Gamma \backslash \SU$ by the left-invariant orthonormal frame $(i, j, k)$ at the identity, where
\[
  i = \begin{pmatrix} i & 0 \\ 0 & -i \end{pmatrix}, \qquad
  j = \begin{pmatrix} 0 & 1 \\ -1 & 0 \end{pmatrix}, \qquad
  k = \begin{pmatrix} 0 & i \\ i & 0 \end{pmatrix}.
\]
Then the inclusion representation $\iota_\Gamma \colon \Gamma \hookrightarrow \SU \subset \SL_2(\C)$ satisfies $c_2(M_\Gamma, \iota_\Gamma) = 1/|\Gamma| \pmod{\Z}$. More generally, if $U \colon \SU \to \SU$ is a smooth map satisfying $U(hg) = r(h)U(g)$ for all $h \in \Gamma$ and $g \in \SU$ for a homomorphism $r \colon \Gamma \to \SU$, then $c_2(M_\Gamma, r) = \deg(U)/|\Gamma| \pmod{\Z}$.
\end{lemma}

\begin{proof}
Form the flat vector bundle $E_r = (\SU \times \C^2)/\Gamma$ under $(g, v) \sim (hg, r(h)v)$, and trivialize $E_r$ globally via $[g, v] \mapsto ([g], U(g)^{-1}v)$ (which is well defined because $U(hg)^{-1} r(h) v = U(g)^{-1} v$). A parallel local section ($v$ constant) has coordinates $w(g) = U(g)^{-1} v$ satisfying $dw + (U^{-1} dU) w = 0$, so in this global frame the flat connection $1$-form is $A_U = U^*(g^{-1} dg)$. For the left-invariant Maurer--Cartan form $\theta = g^{-1} dg$ on $\SU$, $d\theta = -\theta \wedge \theta$, so
\[
  \frac{1}{8\pi^2} \Tr\!\left(\theta \wedge d\theta + \frac{2}{3} \theta \wedge \theta \wedge \theta\right)
  = -\frac{1}{24\pi^2} \Tr(\theta \wedge \theta \wedge \theta).
\]
Because $i, j, k$ pairwise anticommute and $ijk = -I_2$, all six signed summands in $(\theta \wedge \theta \wedge \theta)(i, j, k)$ equal $-I_2$, giving $\Tr((\theta \wedge \theta \wedge \theta)(i, j, k)) = 6 \Tr(-I_2) = -12$. Hence the integrand equals $+\frac{1}{2\pi^2}\, \mathrm{vol}_{S^3}$, where $\mathrm{vol}_{S^3}$ is the unit-sphere Riemannian volume form on $\SU \cong S^3(1) \subset \R^4$ normalized by $\mathrm{vol}_{S^3}(i,j,k) = 1$. Since $\Vol(S^3(1)) = 2\pi^2$, the integral upstairs for $U = \mathrm{id}_{\SU}$ is $+1$. Pulling back by $U$ multiplies the upstairs integral by $\deg(U)$, and dividing by the covering degree $|\Gamma|$ gives $c_2(M_\Gamma, r) = \deg(U)/|\Gamma| \pmod{\Z}$.
\end{proof}

\begin{lemma}\label{lem:joint-injectivity}
For every number field $F$, the product map $\prod_{\tau \colon F \hookrightarrow \C} L_\tau \colon \Bext(F) \to (\C/\Z)^{\Hom(F,\C)}$ is injective. If $F/\Q$ is finite Galois and $x \in \Bext(F)$ has $L_\tau(x)$ independent of $\tau$, then $x$ lies in the image of $\Bext(\Q) \cong \Z/24\Z$, and in particular $24x = 0$.
\end{lemma}

\begin{proof}
Suppose $L_\tau(x) = 0$ in $\C/\Z$ for every $\tau \colon F \hookrightarrow \C$. Under Zickert's projection $\Bext(F) \to B(F)$ to the ordinary Bloch group, the kernel is finite because $F$ contains only finitely many roots of unity \cite[Proposition~4.8]{Zickert2015}. Writing an even-flattened symbol $[z; p, q]$ with $e = \log z + p\pi i$, $h = \log(1-z) + q\pi i$ ($p, q \in 2\Z$), the imaginary part of $R(z; p, q) = \Li_2(z) + \tfrac{1}{2} e(\log(1-z) - q\pi i) - \pi^2/6$ equals $D(z) - \tfrac{1}{2}(\re e\, \im h - \re h\, \im e)$ (using consistent one-sided boundary limits on branch cuts), and the alternating bilinear correction vanishes on any flattened cycle $\sum e \wedge h = 0$. Thus $0 = 4\pi^2 \im L_\tau(x)$ equals the Bloch--Wigner volume of the projection of $x$ at every embedding $\tau$. By Borel's theorem in Bloch-group form \cite[\S2, Theorem~9.1]{NY1999}, the projection of $x$ in $B(F)$ is torsion, so $x$ is torsion in $\Bext(F)$.

Fix one complex embedding $\tau_0 \colon F \hookrightarrow \C$. The induced map $\Bext(F) \to \Bext(\C)$ is injective \cite[Corollary~7.14]{Zickert2015}. Under the isomorphism $\lambda_{2, \C} \colon H_3(\SL_2(\C)^\delta; \Z) \xrightarrow{\sim} \Bext(\C)$, the Dupont--Sah exact sequence \cite{DS1982}, \cite[proof of Corollary~4.2]{GZ2007}
\begin{equation}\label{eq:dupont-sah}
  0 \longrightarrow \Q/\Z \longrightarrow H_3\bigl(\SL_2(\C)^\delta; \Z\bigr) \longrightarrow B(\C) \longrightarrow 0,
\end{equation}
together with Suslin's unique divisibility of $B(\C)$ \cite[Introduction]{Neumann2004}, identifies the torsion subgroup of $\Bext(\C)$ with $\Q/\Z$. For each integer $b \ge 2$, the cyclic subgroup $C_b \subset \SU$ of order $b$ yields by Lemma~\ref{lem:lens} and \cite[Theorem~1.5]{GTZ2015} a class in $\im(H_3(C_b; \Z) \to H_3(\SL_2(\C)^\delta; \Z))$ of order dividing $b$ on which $L_{\C} \circ \lambda_{2,\C}$ evaluates to $1/b \pmod{\Z}$. Hence this class generates the unique cyclic subgroup of order $b$ in $\Bext(\C)_{\mathrm{tors}} \cong \Q/\Z$, and the regulator is faithful on $\Bext(\C)_{\mathrm{tors}}$. Since $L_{\tau_0}(x) = 0$ and $x$ is torsion, $(\tau_0)_*(x) = 0$ and therefore $x = 0$, proving injectivity.

If $F/\Q$ is finite Galois and $L_\tau(x)$ is independent of $\tau$, then for every $\sigma \in \Gal(F/\Q)$ and every $\tau \colon F \hookrightarrow \C$ we have $L_\tau(\sigma x) = L_{\tau \circ \sigma}(x) = L_\tau(x)$, so $\sigma x = x$ by injectivity. By Galois descent \cite[Corollary~7.15]{Zickert2015}, $x$ lies in $\Bext(F)^{\Gal(F/\Q)} = \Bext(\Q)$. Since $\Q$ has no nonreal embeddings, $\Bext(\Q)$ is torsion, and by \cite[Theorem~7.13, \S8]{Zickert2015} it is cyclic of order $w_{\Q} = 2 \prod_p p^{\nu_p}$, where $\nu_p$ is the largest integer with $\zeta_{p^{\nu_p}} + \zeta_{p^{\nu_p}}^{-1} \in \Q$ ($\varphi(p^{\nu_p}) \le 2$). Only $2^{\nu_2} = 4$ and $3^{\nu_3} = 3$ contribute, giving $|\Bext(\Q)| = 2 \cdot 4 \cdot 3 = 24$.
\end{proof}

\subsection*{Sharpness of \texorpdfstring{$24$}{24} and failure of conjugation symmetry alone}
Before proving Theorem~\ref{thm:reciprocity}, we establish the two spherical space-form controls in rank two. Let $Q_8 = \{\pm 1, \pm i, \pm j, \pm k\} \subset \SU$ and put $s \coloneqq -\tfrac{1}{2}(1 + i + j + k) \in \SU$. Direct multiplication gives $s^3 = 1$, $s i s^{-1} = j$, $s j s^{-1} = k$, and $s k s^{-1} = i$, so $\Gamma_{24} \coloneqq Q_8 \rtimes \langle s \rangle \subset \SU$ is the binary tetrahedral group of order~$24$. Put $P \coloneqq \Gamma_{24} \backslash \SU$, oriented as in Lemma~\ref{lem:lens}.

\begin{proposition}\label{prop:tetrahedral}
The irreducible $\SL_2(\C)$ character set of $P = \Gamma_{24} \backslash \SU$ consists of a single point, represented by the inclusion $\iota_P \colon \Gamma_{24} \hookrightarrow \SU \subset \SL_2(\C)$, with $c_2(P, \iota_P) = 1/24 \pmod{\Z}$. Consequently, every universal positive integer multiplier in \cite[Conjecture~1.2]{Nosaka2024} is divisible by $24$.
\end{proposition}

\begin{proof}
Let $r \colon \Gamma_{24} \to \SL_2(\C)$ be irreducible. By Schur's lemma the central involution $-1$ maps to $\pm I_2$. If $r(-1) = I_2$, then $r(i), r(j), r(k) \in \SL_2(\C)$ satisfy $g^2 = I_2$, forcing eigenvalues in $\{\pm 1\}$ of product~$1$, hence $r(i), r(j), r(k) \in \{\pm I_2\}$; each eigenline of $r(s)$ is then preserved by all of $\Gamma_{24}$, contradicting irreducibility. Thus $r(-1) = -I_2$, so $r(i)$ and $r(j)$ anticommute and square to $-I_2$. Diagonalizing $r(i) = \diag(i, -i)$, anticommutativity forces $r(j)$ to be off-diagonal of determinant~$1$, and rescaling the two basis vectors over $\C$ conjugates $(r(i), r(j))$ in $\SL_2(\C)$ to the standard pair $(i, j)$ of Lemma~\ref{lem:lens}, fixing $r(k) = r(i)r(j) = k$. Since conjugation by $r(s)$ permutes $i, j, k$ in the same way as $s$ and the centralizer of $\{i, j\}$ in $\SL_2(\C)$ is $\{\pm I_2\}$, we have $r(s) = \varepsilon s$ with $\varepsilon \in \{\pm 1\}$ and $I_2 = r(s)^3 = \varepsilon^3 s^3 = \varepsilon I_2$, forcing $\varepsilon = 1$. Hence $r$ is $\SL_2(\C)$-conjugate to $\iota_P$, which is irreducible and satisfies $c_2(P, \iota_P) = 1/24 \pmod{\Z}$ by Lemma~\ref{lem:lens}.
\end{proof}

Compare \cite[(4.5), Table~3]{Hikami2006} (which lists $-1/24$ under opposite sign conventions), \cite[Appendix~A.3]{Helle2022} for the binary tetrahedral character table, and \cite[Proposition~3.1]{Nosaka2024} for three-fibered Seifert spaces. Next, let $Q_{20} \subset \SU$ be the dicyclic (binary dihedral) group of order~$20$ generated by $a = \diag(e^{\pi i/5}, e^{-\pi i/5})$ and $j$, with relations $a^5 = j^2 = -1$ and $j a j^{-1} = a^{-1}$, and let $M_{20} \coloneqq Q_{20} \backslash \SU$ be oriented as in Lemma~\ref{lem:lens}.

\begin{proposition}\label{prop:dicyclic}
The irreducible $\SL_2(\C)$ character set of $M_{20} = Q_{20} \backslash \SU$ consists of two points $[\rho_1]$ and $[\rho_3]$, sending $(a, j) \mapsto (a^\ell, j)$ for $\ell \in \{1, 3\}$. Both characters are real-valued (hence individually fixed by complex conjugation) and are interchanged by $\Gal(\Q(\sqrt{5})/\Q)$, with
\[
  c_2(M_{20}, \rho_1) = \frac{1}{20} \pmod{\Z},
  \qquad
  c_2(M_{20}, \rho_3) = \frac{9}{20} \pmod{\Z}.
\]
Their Galois-orbit sum is $1/2 \pmod{\Z}$ (annihilated by $24$), whereas $24\, c_2(M_{20}, \rho_\ell) \ne 0 \pmod{\Z}$ for each $\ell \in \{1, 3\}$. In particular, \eqref{eq:reciprocity-vanishing} fails if $\Aut(\C/\Q)$-orbit constancy of the weights $m_D$ is weakened to invariance under complex conjugation or to arbitrary integer weights.
\end{proposition}

\begin{proof}
For any irreducible $r \colon Q_{20} \to \SL_2(\C)$, $r(j^2) = r(-1) = \pm I_2$. If $r(-1) = I_2$, then $r(j) \in \{\pm I_2\}$ is central, so $r(Q_{20})$ is abelian and reducible. Thus $r(-1) = -I_2$ and $r(a)^5 = -I_2$, so the eigenvalues of $r(a)$ are $\zeta^{\pm 1}$ where $\zeta$ is an odd power $e^{\pi i \ell / 5}$ ($\ell \in \{1, 3, 5\}$). For $\ell = 5$, $\zeta = -1$ makes $r(a) = -I_2$ scalar and $r$ reducible. For $\ell \in \{1, 3\}$, $\zeta \ne \zeta^{-1}$; in an eigenbasis of $r(a)$, $r(j) r(a) r(j)^{-1} = r(a)^{-1}$ forces $r(j)$ to swap the two eigenlines, and rescaling normalizes $(r(a), r(j))$ in $\SL_2(\C)$ to $(a^\ell, j)$. The traces $\Tr(\rho_\ell(a)) = 2\cos(\pi \ell / 5) \in \{(1 \pm \sqrt{5})/2\}$ are the two real roots of $t^2 - t - 1 = 0$, so $[\rho_1]$ and $[\rho_3]$ are fixed by complex conjugation and swapped by $\Gal(\Q(\sqrt{5})/\Q)$.

Write each unit quaternion $g \in \SU$ uniquely as $g = z + w j$ with $z, w \in \C$ and $|z|^2 + |w|^2 = 1$. For odd $\ell \in \{1, 3\}$, define $U_\ell \colon \SU \to \SU$ by
\[
  U_\ell(z + w j) \coloneqq \frac{z^\ell + w^\ell j}{\bigl(|z|^{2\ell} + |w|^{2\ell}\bigr)^{1/2}}.
\]
Left multiplication by $a = e^{\pi i/5}$ sends $(z, w) \mapsto (e^{\pi i/5} z, e^{\pi i/5} w)$ because $a w j = w a j$, so $U_\ell(ag) = a^\ell U_\ell(g)$; left multiplication by $j$ sends $(z, w) \mapsto (-\overline{w}, \overline{z})$, and because $\ell$ is odd, $(-\overline{w})^\ell + \overline{z}^\ell j = j(z^\ell + w^\ell j)$, so $U_\ell(jg) = j U_\ell(g)$. Thus $U_\ell$ is $\rho_\ell$-equivariant. On the dense open set $\{zw \ne 0\} \subset \SU$, writing $z = \cos\theta\, e^{i\alpha}$ and $w = \sin\theta\, e^{i\beta}$ ($\theta \in (0, \pi/2)$), $U_\ell$ maps $(\theta, \alpha, \beta)$ to $(\theta_\ell(\theta), \ell\alpha, \ell\beta)$ where $\theta_\ell(\theta)=\arctan((\tan\theta)^\ell)$ increases diffeomorphically from $0$ to $\pi/2$. Hence $\deg(U_\ell) = \ell^2$, and Lemma~\ref{lem:lens} yields $c_2(M_{20}, \rho_\ell) = \ell^2 / 20 \pmod{\Z}$, matching \cite[Table~3]{Hikami2006} up to overall sign convention. For weights $(m_1,m_3)$ the vanishing holds precisely when $m_1\equiv m_3\pmod5$. Thus unequal weights can work, even though conjugation invariance by itself gives no guarantee.
\end{proof}

\subsection*{Component descent and oriented bordism}
\begin{proof}[Proof of Theorem~\ref{thm:reciprocity}]
Fix a finite presentation of $\pi_1 M$ with generators $\gamma_1, \dots, \gamma_g$. Then $\Hom(\pi_1 M, \SL_n)$ is an affine scheme of finite type over $\Q$; pass to its reduced underlying variety $R$. For each $1 \le d \le n - 1$, the incidence subvariety
\[
  Z_d = \bigl\{(\rho, W) \in R \times_{\Q} \Gr(d, n) : \rho(\gamma_j) W \subseteq W \text{ for } 1 \le j \le g\bigr\}
\]
is Zariski-closed over $\Q$, and because the Grassmannian $\Gr(d, n)$ is projective over $\Q$, the projection $p_1(Z_d) \subseteq R$ is Zariski-closed over $\Q$. Removing $\bigcup_{d=1}^{n-1} p_1(Z_d)$ exhibits $R_{\mathrm{irr}}$ as a quasi-affine variety of finite type over $\Q$ (note also why Nosaka's \cite[Proposition~2.2]{Nosaka2024} cannot be applied blindly at the level of $\SL_2(F)$-orbits: conjugating an absolutely irreducible representation $r \colon \pi_1 M \to \SL_2(F)$ by $\diag(u, 1)$ for a nonsquare $u \in F^\times \setminus (F^\times)^2$ produces a representation conjugate to $r$ in $\SL_2(\C)$ via $\diag(u^{1/2}, u^{-1/2})$ that cannot be conjugated back to $r$ inside $\SL_2(F)$ because the centralizer of $r$ is $\{\pm I_2\}$).

Over $\A$, $(R_{\mathrm{irr}})_{\A}$ decomposes into finitely many irreducible components $V_1, \dots, V_s$, each defined over a finite extension of $\Q$. Because $\A$ is algebraically closed, each $(V_a)_{\C}$ remains irreducible over $\C$, and $V_a(\A) \cap V_b(\A) \ne \emptyset$ if and only if $V_a(\C) \cap V_b(\C) \ne \emptyset$ by Hilbert's Nullstellensatz. By \cite[Expos\'e~XII, Proposition~2.4]{SGA1}, each $(V_a)_{\C}$ is connected in the Euclidean topology, so the Euclidean connected components $U_1, \dots, U_m$ of $R_{\mathrm{irr}}(\C)$ correspond bijectively to the connected components of the intersection graph of $\{V_1, \dots, V_s\}$, and each $U_i$ contains an $\A$-point. Every $\widetilde{\tau} \in \Aut(\C/\Q)$ permutes $\{V_1, \dots, V_s\}$ preserving nonempty intersections, hence induces a permutation of $\{U_1, \dots, U_m\}$. Since $\SL_n(\C)$ is connected, every conjugation orbit $\SL_n(\C) \cdot r$ ($r \in U_i$) is connected and contained in $U_i$, so $q^{-1}(q(U_i)) = U_i$ under the quotient projection $q \colon R_{\mathrm{irr}}(\C) \to \mathcal{R}_{\mathrm{irr}}(M, \SL_n(\C))$. Because the $U_i$ form a finite partition of $R_{\mathrm{irr}}(\C)$ into clopen connected subsets, their images $D_i = q(U_i)$ form a finite partition of $\mathcal{R}_{\mathrm{irr}}(M, \SL_n(\C))$ into clopen connected subsets, giving $\mathcal{C}_n(M) = \{D_1, \dots, D_m\}$ with a well-defined induced action of $\Aut(\C/\Q)$.

To see that $c_n(M, \cdot)$ is constant on each $D_i$ (including at singular points), choose for each irreducible component $(V_a)_{\C}$ a resolution of singularities $\pi_a \colon \widetilde{V}_a \to (V_a)_{\C}$ by a smooth irreducible $\C$-variety \cite[Theorem~1.0.3]{Wlodarczyk2005}. Being proper and birational, $\pi_a$ is surjective, and $\widetilde{V}_a(\C)$ is a connected smooth manifold by \cite[Expos\'e~XII, Proposition~2.4]{SGA1}. Joining preimages in $\widetilde{V}_a(\C)$ by smooth curves and projecting via $\pi_a$, then concatenating across the finite intersection graph, connects any two representations in $U_i$ by a piecewise smooth path $t \mapsto \rho_t$ in $\Hom(\pi_1 M, \SL_n(\C))$ (smooth up to both endpoints of each segment). Along each smooth segment, a global trivialization of the associated flat $\SL_n(\C)$-bundle over $M \times [a,b]$ yields a smooth family of flat connections $A_t$ with $\frac{d}{dt} I_M(A_t) = 2\int_M \Tr(\dot{A}_t \wedge F_{A_t}) = 0$ by Stokes' theorem, and frame changes at the joins preserve $I_M/(8\pi^2) \pmod{\Z}$. Hence $c_n(M, D)$ is well defined on every $D \in \mathcal{C}_n(M)$.

Now choose an algebraic representative $r_D \in q^{-1}(D)(\A)$ for each $D \in \mathcal{C}_n(M)$, and let $F/\Q$ be a finite Galois extension in $\C$ containing $i$, all matrix entries of every $r_D$ (on $\gamma_1, \dots, \gamma_g$), and the fields of definition of $V_1, \dots, V_s$. Set
\[
  X \coloneqq \sum_{D \in \mathcal{C}_n(M)} m_D\, (r_D)_*[M] \in H_3\bigl(\SL_n(F)^\delta; \Z\bigr).
\]
Every embedding $\tau \colon F \hookrightarrow \C$ extends to a field automorphism $\widetilde{\tau} \in \Aut(\C/\Q)$ (extend first to $\A$, fix a transcendence basis of $\C/\A$, and extend to the algebraic closure). For each $D$, $\tau r_D = \widetilde{\tau} r_D$ lies in $\widetilde{\tau}(D)$, so \eqref{eq:integral-compat} and $\Aut(\C/\Q)$-orbit constancy of $m_D$ give
\begin{equation}\label{eq:tau-constancy}
  L_\tau\bigl(\lambda_{n,F}(X)\bigr)
  = \sum_{D \in \mathcal{C}_n(M)} m_D\, c_n(M, \tau r_D)
  = \sum_{D \in \mathcal{C}_n(M)} m_D\, c_n\bigl(M, \widetilde{\tau}(D)\bigr)
  = \sum_{D \in \mathcal{C}_n(M)} m_D\, c_n(M, D),
\end{equation}
which is independent of $\tau$. Applying Lemma~\ref{lem:joint-injectivity} to $x = \lambda_{n,F}(X) \in \Bext(F)$ immediately yields $24x = 0$ and hence $24 \sum_{D \in \mathcal{C}_n(M)} m_D c_n(M, D) = 24 L_{\mathrm{incl}}(x) = 0$ in $\C/\Z$, proving \eqref{eq:reciprocity-vanishing} (with the empty sum giving $0$). Proposition~\ref{prop:tetrahedral} proves optimality of $24$ for $n = 2$.

Finally, we establish the oriented bordism formula \eqref{eq:bordism-residue}. For any discrete group $H$, the natural fundamental-class map $\Omega_3^{\mathrm{SO}}(BH) \to H_3(BH; \Z)$, $[W_3, h] \mapsto h_*[W_3]$, is an isomorphism by the Atiyah--Hirzebruch spectral sequence (passing to finite subcomplexes of $BH$), since $\Omega_1^{\mathrm{SO}}(\mathrm{pt}) = \Omega_2^{\mathrm{SO}}(\mathrm{pt}) = \Omega_3^{\mathrm{SO}}(\mathrm{pt}) = 0$ and $\Omega_0^{\mathrm{SO}}(\mathrm{pt}) = \Z$. Because $i \in F$, $F$ is totally imaginary, so its third Milnor $K$-group satisfies $K_3^{\mathrm{M}}(F) = 0$ by Bass--Tate \cite[Chapter~II, Theorem~2.1(3)]{BT1973}. By Hutchinson--Tao \cite[Theorem~4.7]{HT2009}, the stabilization sequence for the infinite field $F$ gives an exact sequence $H_3(\SL_2(F)^\delta; \Z) \to H_3(\SL_3(F)^\delta; \Z) \to 2K_3^{\mathrm{M}}(F) \to 0$ and isomorphisms $H_3(\SL_3(F)^\delta; \Z) \xrightarrow{\sim} H_3(\SL_n(F)^\delta; \Z)$ for all $n \ge 3$. Consequently, upper-left block inclusion $\iota_{2,n,*} \colon H_3(\SL_2(F)^\delta; \Z) \to H_3(\SL_n(F)^\delta; \Z)$ is surjective for every $n \ge 2$ (trivially for $n = 2$, without Bass--Tate or Hutchinson--Tao). Choose $Y_F \in H_3(\SL_2(F)^\delta; \Z)$ with $\iota_{2,n,*}(Y_F) = X$. Under the bordism identification over $\C$, composing a flat $\SL_2(\C)$ connection $A$ with $\iota_{2,n}$ replaces $A$ by $\diag(A, 0_{n-2})$ and leaves $\Tr(A \wedge dA + \tfrac{2}{3}A^3)$ unchanged, so $c_n \circ \iota_{2,n,*} = c_2$ on $H_3(\SL_2(\C)^\delta; \Z)$. Hence for every $\tau \colon F \hookrightarrow \C$,
\[
  L_\tau\bigl(\lambda_{2,F}(Y_F)\bigr) = c_2(\tau_* Y_F) = c_n\bigl(\iota_{2,n,*}(\tau_* Y_F)\bigr) = c_n(\tau_* X) = \sum_{D \in \mathcal{C}_n(M)} m_D\, c_n(M, D)
\]
is independent of $\tau$. By Lemma~\ref{lem:joint-injectivity}, $\lambda_{2,F}(Y_F) \in \Bext(\Q) \cong \Z/24\Z$. Under the inclusion $\mathrm{incl} \colon F \hookrightarrow \C$, $\Bext(\Q) \hookrightarrow \Bext(\C)$ is injective and $\lambda_{2,\C} \colon H_3(\SL_2(\C)^\delta; \Z) \xrightarrow{\sim} \Bext(\C)$ is an isomorphism, while $[P, \iota_P] \in H_3(\SL_2(\C)^\delta; \Z)$ is killed by $24$ since it factors through the homology of $\Gamma_{24}$ (transfer). Its image under $\lambda_{2,\C}$ thus lies in the unique cyclic subgroup of order $24$ in $\Q/\Z$. The class evaluates under $c_2$ to $+1/24 \pmod{\Z}$ by Proposition~\ref{prop:tetrahedral}, so $[P, \iota_P]$ generates it. Therefore $(\mathrm{incl})_*(Y_F) = k\, [P, \iota_P]$ in $H_3(\SL_2(\C)^\delta; \Z)$ for a unique $k \in \Z/24\Z$. Pushing forward along $\iota_{2,n,*}$ and applying $\Omega_3^{\mathrm{SO}}(B\SL_n(\C)^\delta) \cong H_3(\SL_n(\C)^\delta; \Z)$ gives $[V] = (\mathrm{incl})_*(X) = k\, [P, \iota_{2,n} \circ \iota_P]$, where $[P, \iota_{2,n} \circ \iota_P]$ has exact order $24$ because $24[P, \iota_P] = 0$ and $c_n(P, \iota_{2,n} \circ \iota_P) = 1/24 \pmod{\Z}$. Applying the same lift over a common Galois field to the difference $X - X'$ of two algebraic choices $\{r_D\}$ and $\{r'_D\}$ gives zero regulator at every embedding, hence $(\mathrm{incl})_*(X - X') = 0$ by Lemma~\ref{lem:joint-injectivity}, proving that $[V]$ is independent of the chosen algebraic representatives.
\end{proof}

\begin{remark}\label{rem:rel-chern}
Since $24[V] = 0$ in $\Omega_3^{\mathrm{SO}}(B\SL_n(\C)^\delta)$, one may equivalently choose an oriented nullbordism $W$ over $B\SL_n(\C)^\delta$ with $\partial W = 24 V$, let $E \to W$ be the associated flat $\C^n$-bundle with flat connection $\nabla$, fix smooth sections of the flat $\SL_n(\C)$-bundles on each copy of $M$ in $V$, and repeat those same sections identically across all $24$ copies of $V$ to form a boundary trivialization $s$ of $E|_{\partial W}$. Choosing any $\SL_n(\C)$-connection $\nabla_0$ on $E$ that coincides with the product connection in the frame $s$ near $\partial W$, the relative Chern--Weil formula with $c_2^{\rm top}=\Tr(F\wedge F)/(8\pi^2)$ for a trace-free connection and transgression along $(1-t)\nabla_0 + t\nabla$ (where $F_\nabla = 0$ in the bulk and the collar path $tA$ integrates to $\frac{1}{4\pi^2}\int_0^1 \Tr(A \wedge (t\,dA + t^2 A \wedge A))\,dt = \frac{1}{8\pi^2}\Tr(A \wedge dA + \tfrac{2}{3}A^3)$) gives $0-\langle c_2^{\rm top}(E,s),[W,\partial W]\rangle=24\sum_D m_D I_M(A_D)/(8\pi^2)$ if the same frame is used on the copies indexed by each $D$. Thus $k \equiv -\langle c_2^{\rm top}(E, s), [W, \partial W]\rangle \pmod{24}$ independently of $W$ and the chosen sections on $V$. We restrict Theorem~\ref{thm:reciprocity} to closed manifolds and $G = \SL_n(\C)$; general simple Lie groups involve Dynkin index factors on $H^4(BG; \Z)$, while the torus-boundary setting of \cite[Conjecture~4.1]{Nosaka2024} requires separate framing and period conventions whenever peripheral holonomies have eigenvalues $-1$.
\end{remark}

\section{Torsion denominators and half surgery on the mirror of \texorpdfstring{$5_2$}{5\_2}}\label{sec:half-surgery}

\subsection*{A cyclotomic denominator bound}
When all conjugate volumes of an irreducible representation vanish, the cyclotomic Galois action on $\Q/\Z \subset H_3(\SL_2(\C)^\delta; \Z)$ bounds its rational denominator in terms of the degree of its character field.

\begin{lemma}\label{lem:denom}
Let $N$ be a closed connected oriented smooth three-manifold and let $r \colon \pi_1 N \to \SL_2(\C)$ be an irreducible algebraic model whose character $\chi_r = \Tr \circ r$ takes values in a number field $F$ with $[F : \Q]$ dividing $4$. If $c_2(N, r) \in \Q/\Z$ (equivalently, if all conjugate volumes vanish when $r$ models unitary holonomy), then the reduced denominator of $c_2(N, r)$ is at most $240$.
\end{lemma}

\begin{proof}
Enlarge the field of entries of $r$ to contain $i$. By Proposition~\ref{prop:comparison} and injectivity in Theorem~\ref{thm:mares}(1), rationality of $c_2(N, r)$ implies $\beta(r) = 0$. In the Dupont--Sah exact sequence \eqref{eq:dupont-sah}, the projection $H_3(\SL_2(\C)^\delta; \Z) \to B(\C)$ sends $A_* \coloneqq r_*[N]$ after rationalization (which is injective on $B(\C)$ by Suslin's unique divisibility \cite[Introduction]{Neumann2004}) to the image of $\beta(r)$, hence to $0$. Thus $A_*$ lies in the torsion subgroup $\Q/\Z \subset H_3(\SL_2(\C)^\delta; \Z)$. Let $m \ge 1$ be the order of $A_*$; then $m\, c_2(N, r) = 0$ in $\C/\Z$, so the reduced denominator of $c_2(N, r)$ divides $m$.

For $m = 1$ the bound is trivial; suppose $m \ge 2$. As shown in Lemma~\ref{lem:joint-injectivity} via Lemma~\ref{lem:lens}, the unique cyclic subgroup $T_m \subset H_3(\SL_2(\C)^\delta; \Z)$ of order $m$ is the image of $H_3(C_m; \Z) \cong \Z/m\Z$ under the diagonal inclusion $\zeta \mapsto \diag(\zeta, \zeta^{-1})$ of the group $C_m = \mu_m(\C)$ of $m$th roots of unity. On $BC_m$, the defining two-dimensional bundle splits as $L \oplus L^{-1}$ where $t = c_1(L)$ generates $H^2(BC_m; \Z) \cong \Z/m\Z$, so the universal second Chern class restricts to $c_2(L \oplus L^{-1}) = -t^2$, which generates $H^4(BC_m; \Z) \cong \Z/m\Z$. By finite-group averaging the Bockstein $H^3(BC_m;\C/\Z)\to H^4(BC_m;\Z)$ is an isomorphism. The universal coefficient theorem identifies its source naturally with $\Hom(H_3(BC_m;\Z),\C/\Z)$ since $\C/\Z$ is divisible. Raising roots to the $a$th power for $a\in(\Z/m\Z)^\times$ pulls $t$ back to $at$, so it acts on $H^4$ and on this character group by $a^2$. Characters separate the elements of the cyclic group $H_3(BC_m;\Z)$. By naturality it acts on this homology and on its image $T_m$ by $a^2$ as well.

Every field automorphism $\sigma \in \Aut(\C/F)$ fixes the character $\chi_r$, hence conjugates the irreducible representation $r$ to an $\SL_2(\C)$-equivalent representation $\sigma r \sim r$. Because inner automorphisms act trivially on group homology, $\sigma_*(A_*) = (\sigma r)_*[N] = r_*[N] = A_*$. Restricting $\sigma$ to $\mu_m(\C)$ sends a primitive $m$th root $\zeta_m$ to $\zeta_m^a$ for some $a \in (\Z/m\Z)^\times$, and $\sigma_*(A_*) = a^2 A_*$ in $T_m$ forces $a^2 \equiv 1 \pmod{m}$. The subgroup $H \le (\Z/m\Z)^\times$ of restrictions of $\Aut(\C/F)$ to $\Q(\zeta_m)$ corresponds to $\Gal(\Q(\zeta_m) / (F \cap \Q(\zeta_m)))$ and has index $[F \cap \Q(\zeta_m) : \Q]$, which divides $[F : \Q]$ and therefore divides $4$. Since $H \subseteq \ker\bigl(a \mapsto a^2 \text{ on } (\Z/m\Z)^\times\bigr)$, the image of the squaring map on $(\Z/m\Z)^\times$ has order dividing $4$.

Write $m = 2^b \prod_{p \text{ odd}} p^{e_p}$. Each odd prime power $p^e \parallel m$ ($e \ge 1$) contributes a cyclic factor of squaring-image size $p^{e-1}(p-1)/2$, which divides $4$ only for $p^e \in \{3, 5\}$, so the odd part of $m$ divides $15$. The $2$-primary factor $(\Z/2^b\Z)^\times$ has squaring-image size $2^{\max(b-3, 0)}$, forcing $b \le 5$; moreover, if $5 \mid m$, then $5$ already contributes a factor of $2$ to the squaring-image size, forcing $2^{\max(b-3,0)} \le 2$ and hence $b \le 4$. Therefore $m \le \max(32 \cdot 3, 16 \cdot 15) = 240$.
\end{proof}

\subsection*{Exact character variety of \texorpdfstring{$Y = S^3_{1/2}(5_2^*)$}{Y = S3\_1/2(5\_2*)}}
We now carry out an exact algebraic determination of all irreducible $\SL_2(\C)$ characters of $\pi_1 Y$, using the marked presentation of $-Y = S^3_{-1/2}(5_2)$ from \cite[\S7.2, p.~53]{NST2024} (compare \cite[\S4, Table~1, Remark~4.3 and Lemma~4.4]{MNT2026}) so that no numerical root matching or Casson-invariant perturbation is required. Define
\begin{equation}\label{eq:trace-polys}
  \begin{aligned}
    p_2(z) &\coloneqq z^2 - z - 1,\\
    p_4(z) &\coloneqq z^4 - 2z^3 - 3z^2 + 6z - 1,\\
    p_6(z) &\coloneqq z^6 - z^5 - 4z^4 + 3z^3 + 3z^2 - 2z + 1,
  \end{aligned}
\end{equation}
and for $d \in \{2, 4, 6\}$ set $f_{2d}(L) \coloneqq L^d p_d(L + L^{-1}) \in \Z[L]$.

\begin{proposition}\label{prop:trace-classification}
Let $Y = S^3_{1/2}(5_2^*)$ and identify $\pi_1 Y = \pi_1(-Y)$ via the description $-Y = S^3_{-1/2}(5_2)$, with preferred longitude $\lambda$ of $5_2$.
\begin{enumerate}
  \item[\textup{(1)}] For every irreducible representation $r \colon \pi_1 Y \to \SL_2(\C)$, the longitude trace $z = \Tr(r(\lambda))$ is a root of $p_2(z)$, $p_4(z)$, or $p_6(z)$. Conversely, each of the $12$ complex roots of $p_2 p_4 p_6$ is realized by a unique $\SL_2(\C)$-conjugacy class of irreducible representations, whose character takes values in $\Q(z)$ and admits an algebraic model over $\Q(L)$ where $L + L^{-1} = z$.
  \item[\textup{(2)}] Among the $12$ irreducible characters, $p_2$ gives $2$ compact $\SU$ characters, $p_4$ gives $2$ compact $\SU$ and $2$ split $\SL_2(\R)$ characters, and $p_6$ gives $4$ compact $\SU$ characters and $1$ complex-conjugate nonreal pair. The nonreal pair of $p_6$ consists of the $\SL_2(\C)$ lift of the hyperbolic holonomy of $Y$ and its complex conjugate, so every character from $p_6$ is Galois conjugate over $\Q$ to a representation of nonzero volume $\pm \Vol_{\mathrm{hyp}}(Y)$.
\end{enumerate}
\end{proposition}

\begin{proof}
Write $[a, b] = a b a^{-1} b^{-1}$ and put $w = [y, x^{-1}]^2$ and $v = [x, y^{-1}]^2$. By \cite[\S7.2]{NST2024}, the exterior of $5_2$ has fundamental group $\langle x, y \mid w x = y w \rangle$ with meridian $x$ and canonical longitude $\lambda = v w$, so $\pi_1(-Y) = \langle x, y \mid w x = y w,\, x = \lambda^2 \rangle$.

Let $r \colon \pi_1(-Y) \to \SL_2(\C)$ be irreducible. Because $x$ and $y$ are conjugate in $\pi_1(-Y)$ and cannot map to $\pm I_2$ (otherwise the two generators have the same scalar image), $r(x)$ and $r(y)$ share eigenvalues $M, M^{-1} \in \C^\times$. An $M$-eigenvector of $r(x)$ and an $M^{-1}$-eigenvector of $r(y)$ must be linearly independent (otherwise they span a common invariant line), and in this basis rescaling normalizes $X = r(x)$ and $B = r(y)$ to
\begin{equation}\label{eq:riley-normal-form}
  X = \begin{pmatrix} M & M^{-1} \\ 0 & M^{-1} \end{pmatrix}, \qquad
  B = \begin{pmatrix} M & 0 \\ -M u & M^{-1} \end{pmatrix} \qquad (u \in \C),
\end{equation}
since $X_{12} = 0$ would leave the second basis line invariant under both $X$ and $B$. Because $\lambda$ commutes with $x$ and $X$ is nonscalar, $H \coloneqq r(\lambda) = [X, B^{-1}]^2 W$ (where $W \coloneqq [B, X^{-1}]^2$) is upper triangular, even when $M = \pm 1$. Put $L \coloneqq H_{11} \in \C^\times$; then $X = H^2$ forces $M = L^2$, and $z = \Tr H = L + L^{-1}$.

Direct $2 \times 2$ matrix multiplication gives
\[
  \phi(M, u) \coloneqq M(W X - B W)_{12} = -(M^4 + M^{-4})u + (M^2 + M^{-2})(2 + 3u + 2u^2) - (3 + 6u + 3u^2 + u^3),
\]
so $-\phi$ is monic cubic in $u$. Reducing $H_{11}$ modulo $-\phi(M, u) = 0$ in $\Q(M)[u]$ yields
\[
  h(M, u) = (M^4 - M^8)u^2 + (M^{10} - 2M^8 + M^6 + 2M^4 - 2M^2)u + 1 - 2M^2 + M^4 + M^6 - 2M^8.
\]
Any solution satisfies $-\phi(M, u) = 0$ and $h(M, u) - L = 0$. Write $-\phi = u^3 + c_2 u^2 + c_1 u + c_0$, let $U = \left(\begin{smallmatrix} 0 & 0 & -c_0 \\ 1 & 0 & -c_1 \\ 0 & 1 & -c_2 \end{smallmatrix}\right)$ be its $3 \times 3$ companion matrix in the basis $(1, u, u^2)$ of $\C[u]/(-\phi)$, and let $T = h(M, U) - L I_3$ be multiplication by $h - L$. Expanding $\det T$ directly gives
\[
  \det T = -L^3 - M^{14} + L^2(1 - 2M^2 - 2M^4 + M^8 - M^{10}) + L M^4(-1 + M^2 - 2M^6 - 2M^8 + M^{10}),
\]
and substituting $M = L^2$ factors $\det T$ identically in $\Z[L]$ as
\begin{equation}\label{eq:det-factor}
  \det T\big|_{M = L^2} = L^2 (L + 1)^3 f_4(L) f_8(L) f_{12}(L).
\end{equation}
Evaluation at $(L, u)$ annihilates $\im T$, so $\det T|_{M = L^2} = 0$. Here $L \ne 0$. At $L = -1$ ($M = 1$), we have $-\phi(1, u) = u^3 - u^2 + 2u - 1$, whereas $(X - H^2)_{12}$ reduces modulo $u^3 - u^2 + 2u - 1$ to $-8u^2 + 8u - 19$; since $u^3 - u^2 + 2u - 1$ has no root in $\{\pm 1\}$ it is irreducible over $\Q$, hence coprime to $-8u^2 + 8u - 19$, excluding $L = -1$.

Each $p_d(z)$ ($d = 2, 4, 6$) is irreducible over $\Q$: reducing $p_2, p_6$ modulo~$2$ and $p_4$ modulo~$3$, one checks $\gcd(p_d(z), z^{p^j} - z) = 1$ in $\mathbb{F}_p[z]$ for $1 \le j \le d/2$ (specifically, $z^2 - z \equiv 1 \pmod{p_2}$ and $z^8 - z \equiv 1 \pmod{p_6}$ over $\mathbb{F}_2$, while $z^9 - z \equiv z^3 - z^2 + z \pmod{p_4}$ over $\mathbb{F}_3$). Moreover, $p_d(0) \in \{\pm 1\}$ and $p_d(\pm 2) \ne 0$ ($p_2(2) = 1$, $p_2(-2) = 5$, $p_4(2) = -1$, $p_4(-2) = 7$, $p_6(2) = 1$, $p_6(-2) = 25$), so the $24$ roots of $f_4 f_8 f_{12}$ are simple (as $L \mapsto L + L^{-1}$ ramifies only at $L = \pm 1$, $z = \pm 2$) and satisfy $M = L^2 \ne M^{-1}$ (since $L^4 = 1 \implies z \in \{0, \pm 2\}$). At a simple zero $L$ of $\det T|_{M = L^2}$, the matrix $T$ has corank~$1$ (if $\operatorname{corank} T \ge 2$, every $2 \times 2$ cofactor of $T$ would vanish at $L$, forcing $\frac{d}{dL}(\det T|_{M=L^2}) = 0$), so at most one value of $u \in \C$ can satisfy $-\phi(L^2, u) = h(L^2, u) - L = 0$ (two distinct roots $u \ne u'$ would yield linearly independent evaluation functionals on $\operatorname{span}(1, u, u^2)$ vanishing on $\im T$).

Conversely, define explicit polynomials $u_2(z) \coloneqq -1$, $u_4(z) \coloneqq z^3 - z^2 - 3z + 1$, and $u_6(z) \coloneqq z^5 - 4z^3 - z^2 + 3z - 1$. Substituting $M = L^2$, $z = L + L^{-1}$, and $u = u_d(z)$ into \eqref{eq:riley-normal-form}, clearing powers of $L$, and dividing by $f_{2d}(L)$ in $\Q[L]$ leaves remainder zero in all four entries of $W X - B W$ and $H^2 - X$, as well as in $H_{11} - L$ and $\Tr H - z$, while $\det(X B - B X)$ is coprime to $f_{2d}(L)$ (confirming irreducibility). Interchanging $L$ and $L^{-1}$ preserves $z$ and $u_d(z)$ and merely swaps the order of the two distinct eigenvalues $M \ne M^{-1}$ in the normal form, yielding an $\SL_2(\C)$-conjugate pair: indeed, $\Tr X = \Tr B = z^2 - 2$ and $\Tr(X B^{-1}) = 2 + u$ determine any irreducible $\SL_2(\C)$ pair $(X, B)$ up to $\SL_2(\C)$-conjugacy (diagonalize $X = \diag(M, M^{-1})$, solve uniquely for $B_{11}, B_{22}$ from $\Tr B$ and $\Tr(X B^{-1})$, and fix the off-diagonal entries of $B$ via $\det B = 1$ and diagonal conjugation). Hence the $12$ roots of $p_2 p_4 p_6$ parameterize bijectively the $12$ irreducible characters of $\pi_1 Y$, and any $\sigma \in \Aut(\C/\Q(z))$ fixes the character, placing its values in $\Q(z)$.

For part~(2), let $z$ be a real root. The irreducible pair $(X,B)$ is conjugate into $\SU$ exactly when
\begin{equation}\label{eq:su2-test}
  |z| < 2 \qquad \text{and} \qquad z^4 - 4z^2 < u_d(z) < 0.
\end{equation}
Indeed, unit quaternions of common nonscalar trace $2\cos\theta = z^2 - 2 \in (-2, 2)$ ($\theta \in (0, \pi)$) and unit axes $a, b \in S^2$ satisfy $\Tr(g_1 g_2^{-1}) = 2(\cos^2\theta + \sin^2\theta\, (a \cdot b))$. The pair is irreducible if and only if $a \cdot b \in (-1, 1)$. Matching $2 + u = \Tr(X B^{-1})$ to $2(\cos^2\theta + \sin^2\theta\, (a \cdot b))$ and using $4\sin^2\theta = 4 - (z^2 - 2)^2 = 4z^2 - z^4$ gives precisely \eqref{eq:su2-test}. Conversely, any inner product strictly between $-1$ and $1$ occurs for two nonparallel unit axes. The resulting pair is irreducible and has the required three traces, hence is conjugate to $(X,B)$.

Here is an integer certificate for the real roots. Each entry $a$ specifies the interval $(a,a+1)/10^4$. In each row $p_d$ has opposite signs at the endpoints, and the last columns give the signs throughout the interval, with $g_d=u_d-z^4+4z^2$.
\begin{center}
\begin{tabular}{crcc}
\toprule
$d$ & $a$ & $u_d$ & $g_d$\\
\midrule
$2$ & $-6181,\ 16180$ & $-$ & $+$\\
$4$ & $-17747,\ 13604$ & $-$ & $+$\\
$4$ & $1858$ & $+$ & $+$\\
$4$ & $22283$ & $+$ & $-$\\
$6$ & $-15605,\ -11552,\ 12578,\ 19629$ & $-$ & $+$\\
\bottomrule
\end{tabular}
\end{center}
For instance, all these checks can be made with integers. For $f=\sum c_jz^j$ of degree at most six put $b_j(t)=10^{4(6-j)}c_jt^j$. For $f=p_d$ multiply the sums $\sum b_j(a)$ and $\sum b_j(a+1)$ to obtain a negative integer. For $f=u_d,g_d$, sum the smaller endpoint values term by term for a lower bound on $10^{24}f$ and the larger ones for an upper bound. Both have the indicated sign since each monomial is monotone on each interval and direct substitution gives strict bounds.

This accounts for every quadratic and quartic root. The two quartic roots with positive $u_4$ are split. For $a=22283$ we can take $L$ real in the Riley matrices. For $a=1858$ the meridian trace $2c=z^2-2$ is strictly between $-2$ and $2$. Put $s=\sqrt{1-c^2}$, $A=\left(\begin{smallmatrix}c&-s\\s&c\end{smallmatrix}\right)$ and $B'=DAD^{-1}$ with $D=\diag(t,t^{-1})$, $t>1$. Then
\[
 \Tr(A(B')^{-1})=2c^2+s^2(t^2+t^{-2}).
\]
As $t$ increases from $1$, this runs from $2$ to infinity. Choose it to give $2+u_4$. The eigenlines of $A$ have slopes $\pm i$, those of $B'$ have slopes $\pm i/t^2$, so this real pair is irreducible. The three traces again identify the complex conjugacy class. In particular only one quartic root is outside $(-2,2)$.

It remains to account for the last two sextic roots. The twist knot $5_2$ is hyperbolic and two-bridge. The nonintegral slope $-1/2$ is nonexceptional by Brittenham--Wu \cite[Theorem~1.1(3), Remark~6.3]{BW2001}, so $Y$ is hyperbolic. Its integral homology is that of $S^3$ since the surgery numerator is one. Thus $H^1(Y;\Z/2)=H^2(Y;\Z/2)=0$, so the geometric $\PSL_2(\C)$ holonomy has a unique lift to $\SL_2(\C)$, which is irreducible since a cocompact lattice is nonelementary. Its absolute representation volume is $\Vol_{\rm hyp}(Y)>0$. A representation with real longitude trace is conjugate to its complex conjugate by part~(1), so its volume is zero by \cite[Lemma~2.4]{MNT2026}. The holonomy lift and its conjugate therefore occupy two distinct nonreal roots. These exhaust the remaining degree and prove that the four displayed sextic intervals each contain just one root. Irreducibility of $p_6$ over $\Q$ and uniqueness in part~(1) give one Galois orbit containing all six.
\end{proof}

\begin{example}[An explicit compact counterexample for $\Kthree$ Problem~3.64]\label{ex:explicit-compact}
One can verify a single compact transcendental realizer on $p_6$ directly by rational arithmetic on the interval $J = (1.9629, 1.9630) \subset (-2, 2)$, without invoking Sturm counts on the other roots. At the endpoints $a_0 = 19629/10000$ and $b_0 = 19630/10000$, direct evaluation gives $p_6(a_0) < 0 < p_6(b_0)$, while on $[a_0, b_0]$ we have $p'_6(z) = 6z^5 - 5z^4 - 16z^3 + 9z^2 + 6z - 2 \ge 6a_0^5 - 5b_0^4 - 16b_0^3 + 9a_0^2 + 6a_0 - 2 > 24$, isolating a unique root $z_* \in J$. Monotone endpoint bounds on $[a_0, b_0]$ give
\begin{gather*}
  z_*^4 - 4z_*^2 \le b_0^4 - 4a_0^2 < -\frac{1}{2},\\
  -\frac{1}{10} < a_0^5 - 4b_0^3 - b_0^2 + 3a_0 - 1 \le u_6(z_*) \le b_0^5 - 4a_0^3 - a_0^2 + 3b_0 - 1 < -\frac{1}{20},
\end{gather*}
so \eqref{eq:su2-test} holds strictly at $z_*$. Hence the unique irreducible representation class at $z_*$ is equivalent to a flat $\SU$ connection on $Y$, and Proposition~\ref{prop:trace-classification}(2) together with Theorem~\ref{thm:dichotomy} proves that every real lift of its Chern--Simons invariant is transcendental.
\end{example}

\begin{proof}[Proof of Corollary~\ref{cor:k3-problem}]
By Proposition~\ref{prop:trace-classification}(2), each of the four real roots of $p_6$ defines an irreducible flat $\SU$ connection on $Y$ with an algebraic model over $\Q(L)$ having a Galois conjugate equivalent to the hyperbolic holonomy lift $r_{\mathrm{hyp}}$, whose volume has absolute value $\Vol_{\mathrm{hyp}}(Y) > 0$. Theorem~\ref{thm:dichotomy} gives transcendence on all four connections including the one at $z_*$ in Example~\ref{ex:explicit-compact}. The assertion about $r_0$ follows from the two parts of Theorem~\ref{thm:nst-orbit} below. Part~(1) and its proof put a character realizing $r_0$ on the sextic orbit, and part~(2) separates the four compact values even modulo $\Z$. Two irreducible unitary representations conjugate in $\SL_2(\C)$ are conjugate in $\SU$ by polar decomposition. This recovers uniqueness in \cite[Proposition~4.1]{MNT2026} without assigning the minimizer to a particular interval.
\end{proof}

\subsection*{Filtered instanton invariants and sextic orbit relations}
\begin{proof}[Proof of Theorem~\ref{thm:nst-orbit}]
(1) Because $Y$ is an integral homology three-sphere, $H_1(Y; \Z) = 0$, so every reducible $\SU$ representation of $\pi_1 Y$ is trivial and has integral Chern--Simons lifts ($0 \pmod{\Z}$). By Proposition~\ref{prop:trace-classification}, every nontrivial flat $\SU$ connection on $Y$ is irreducible and arises from $p_2$, $p_4$, or $p_6$. For any character coming from $p_2$ or $p_4$, all Galois conjugates over $\Q$ have real characters in the totally real fields $\Q[z]/(p_2)$ (degree~$2$) or $\Q[z]/(p_4)$ (degree~$4$) and therefore have zero representation volume \cite[Lemma~2.4]{MNT2026}. By Theorem~\ref{thm:mares}(3) applied over a common Galois field containing the models and $i$, Proposition~\ref{prop:comparison} and Lemma~\ref{lem:denom}, their Chern--Simons values are rational with reduced denominators at most $240$, so every strictly positive lift is at least $1/240 > 1/264$. Thus no reducible unitary character or character from $p_2,p_4$ has a lift in $(0, 1/264)$. Any critical value of $c_2(Y, \cdot)$ with a lift in $(0, 1/264)$ must therefore come from $p_6$, hence is transcendental by the first assertion of Corollary~\ref{cor:k3-problem}.

For the filtered instanton invariant, $+1$ surgery on $5_2^*$ satisfies $S^3_1(5_2^*) \cong -\Sigma(2, 3, 11)$ in the orientation convention of \cite[\S\S1.4, 7.2]{NST2024}. Since $11 = 2 \cdot 3 \cdot 2 - 1$, the Fintushel--Stern invariant satisfies $R(2, 3, 11) = 1 > 0$ \cite[after Corollary~1.4]{NST2024}, so \cite[Corollary~1.4]{NST2024} gives $r_s(-\Sigma(2, 3, 11)) = \frac{1}{4 \cdot 2 \cdot 3 \cdot 11} = \frac{1}{264}$ for all $s \in [-\infty, 0]$. In particular $r_{-\infty}(S^3_1(5_2^*)) < \infty$, which implies negative Fr\o yshov invariant $h(S^3_1(5_2^*)) < 0$ by \cite[Corollary~1.3]{NST2024}. Applying the surgery monotonicity theorem \cite[Theorem~5.12]{NST2024} to $K = 5_2^*$ yields
\[
  0 < r_s(Y) < r_s\bigl(S^3_1(5_2^*)\bigr) = \frac{1}{264} \qquad \text{for every } s \in [-\infty, 0].
\]
By \cite[Lemma~3.4]{NST2024}, the finite number $r_s(Y)$ belongs to the positive lifted irreducible $\SU$ Chern--Simons spectrum $\Lambda^*_Y$, so the first paragraph implies that $r_s(Y)$ is transcendental for every $s \in [-\infty, 0]$.

(2) By Proposition~\ref{prop:trace-classification}(1), $\mathcal{R}_{\mathrm{irr}}(Y, \SL_2(\C))$ is a finite $12$-point space decomposed into three $\Aut(\C/\Q)$-orbits of sizes $2$, $4$, and $6$ corresponding to $p_2$, $p_4$, and $p_6$. Applying Theorem~\ref{thm:reciprocity} with weight~$1$ on one orbit and~$0$ on the others shows that each orbit sum lies in $\frac{1}{24}\Z/\Z$. For the two split $\SL_2(\R)$ characters of $p_4$ as well as the four compact characters of $p_2$ and $p_4$, all conjugates over $\Q$ have real character and zero volume; over a totally imaginary Galois field $K \ni i$ containing their algebraic models, Theorem~\ref{thm:mares}(3) gives $\beta(r) = 0$, Proposition~\ref{prop:comparison} gives $c_2(Y, r) \in \Q/\Z$, and Lemma~\ref{lem:denom} bounds all six reduced denominators by $240$.

Finally, let $r_1, \dots, r_6 \colon \pi_1 Y \to \SL_2(K)$ be algebraic models of the six characters of $p_6$ over a finite Galois extension $K/\Q$ containing $i$ and all roots of $f_{12}(L)$, ordered so that $r_1, \dots, r_4$ are the four compact $\SU$ characters and $r_5, r_6$ are the nonreal conjugate pair ($r_6 \sim \overline{r}_5$). Modulo~$5$, direct multiplication in $\mathbb{F}_5[z]$ gives
\[
  p_6(z) \equiv (z + 2)(z^5 + 2z^4 + 2z^3 - z^2 - 2) \pmod{5},
\]
where $q_5(z) = z^5 + 2z^4 + 2z^3 - z^2 - 2$ is irreducible over $\mathbb{F}_5$ ($\gcd(q_5, z^5 - z) = \gcd(q_5, z^{25} - z) = 1$ in $\mathbb{F}_5[z]$) and coprime to $z + 2$. By Dedekind's theorem, the Galois group $G_6 \le S_6$ of $p_6$ over $\Q$ is transitive and contains a $5$-cycle fixing one root and cycling the other five, so the point stabilizer is transitive on the complement and $G_6$ acts doubly transitively on $\{1, \dots, 6\}$. At the inclusion $K \hookrightarrow \C$, the Bloch--Wigner volume vector $\bigl(D_{\mathrm{incl}}(\beta(r_j))\bigr)_{j=1}^6$ is $(0, 0, 0, 0, V, -V)$ with $V = \Vol(Y, r_5) = \pm \Vol_{\mathrm{hyp}}(Y) \ne 0$. As $\sigma$ ranges over $\Gal(K/\Q)$, double transitivity places the nonzero entries $(V, -V)$ at every ordered pair of distinct indices $(a, b)$ ($1 \le a \ne b \le 6$). Hence for $\alpha = (\alpha_1, \dots, \alpha_6) \in \Q^6$, the class $\beta_\alpha = \sum_{j=1}^6 \alpha_j \beta(r_j) \in B(K)_{\Q}$ satisfies $D_\sigma(\beta_\alpha) = (\alpha_a - \alpha_b) V = 0$ for all $\sigma$ if and only if $\alpha_1 = \dots = \alpha_6$. By Theorem~\ref{thm:mares}(3), $\beta_\alpha = 0$ if and only if $\alpha_1 = \dots = \alpha_6$. Choosing any complex lifts $\widetilde{c}_j$ of $c_2(Y, r_j)$ ($1 \le j \le 6$), Proposition~\ref{prop:comparison} shows that $-\widetilde{c}_j$ represents $\mathcal{R}_{\mathrm{incl}}(\beta(r_j))$, so Theorem~\ref{thm:mares}(2) implies that $\sum_{j=1}^6 \alpha_j \widetilde{c}_j$ is algebraic over $\Q$ if and only if $\alpha_1 = \dots = \alpha_6$, while for $\alpha_1 = \dots = \alpha_6 = 1$ we already have $\sum_{j=1}^6 \widetilde{c}_j \in \frac{1}{24}\Z$ by Theorem~\ref{thm:reciprocity}. Specializing to $\alpha_5 = \alpha_6 = 0$ forces $\alpha_1 = \alpha_2 = \alpha_3 = \alpha_4 = 0$, so $\beta(r_1), \dots, \beta(r_4)$ are $\Q$-linearly independent and $1, \widetilde{c}_1, \widetilde{c}_2, \widetilde{c}_3, \widetilde{c}_4$ are $\Q$-linearly independent by Theorem~\ref{thm:mares}(2).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cobordism-order}]
The negative-orientation clause of \cite[Theorem~5.12]{NST2024} gives $r_0(-Y) = \infty$, while Theorem~\ref{thm:nst-orbit}(1) shows that $r_0(Y) < 1/264$ is finite and transcendental. By \cite[Corollary~5.2]{NST2024}, $r_0(m[Y]) = r_0(Y)$ for every integer $m \ge 1$. Because $r_0(m[Y])$ is finite and irrational, \cite[Proposition~1.17]{NST2024} implies $m[Y] \notin \Theta^3_G$ for every $m \ge 1$, and closure of the subgroup $\Theta^3_G \le \Theta^3_{\Z}$ under negation gives $m[Y] \notin \Theta^3_G$ for all $m \in \Z \setminus \{0\}$.
\end{proof}

\bibliographystyle{amsplain}
\bibliography{refs}

\end{document}